\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,textwidth=6.28in,textheight=9.04in,headheight=15pt,headsep=16pt,footskip=27pt,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,booktabs,array,microtype}
\usepackage{xcolor,fancyhdr}
\definecolor{linkgray}{gray}{0.12}
\usepackage[unicode,colorlinks,allcolors=linkgray,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Sigma-1-1 completeness of exact infinite-round LOCC and depth beyond every hyperarithmetic bound},pdfauthor={Qian Peng and Peiwei Wu},pdfsubject={Quantum information and computability theory}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[lemma]{Definition}
\newcommand{\N}{\mathbb N}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\F}{\mathcal F}
\newcommand{\T}{\mathcal T}
\newcommand{\Pw}{\mathbb P}
\newcommand{\an}{\Sigma^1_1}
\newcommand{\coan}{\Pi^1_1}
\newcommand{\Hyp}{\mathrm{HYP}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\ran}{\operatorname{ran}}
\newcommand{\dist}{\operatorname{dist}}

\newcommand{\one}{\mathbf 1}
\newcommand{\dd}{\mathrm d}
\newcommand{\rv}{\mathcal R}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{\mbox{doi:\nolinkurl{#1}}}}
\newcommand{\hexpaper}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\newcommand{\cfpaper}[2]{\href{https://github.com/diegoxfx/quantum-spin-preprints/tree/#1/papers/#2}{Manuscript and source}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\sect}[1]{Section~\ref{#1}}
\newcommand{\lem}[1]{Lemma~\ref{#1}}
\newcommand{\thm}[1]{Theorem~\ref{#1}}
\newcommand{\prop}[1]{Proposition~\ref{#1}}
\newcommand{\eq}[1]{\eqref{#1}}
\title{\vspace{-1.5em}\LARGE\bfseries
  $\boldsymbol{\Sigma^1_1}$-completeness of exact infinite-round LOCC\\[3pt]
  and depth beyond every hyperarithmetic bound}
\author{Qian Peng\thanks{Corresponding author. Email: \texttt{qianpeng@student.unimelb.edu.au}} \and Peiwei Wu}
\date{December 27, 2026}

\begin{document}
\maketitle
\begin{abstract}
Suppose a channel admits arbitrarily accurate finite protocols using local operations and classical communication (LOCC).
Can one protocol implement it exactly and stop almost surely?
Can the parties at least achieve convergence by truncating one protocol at common increasing depths?
Both problems are lightface $\an$-complete even for real rational separable bipartite channels in fixed dimensions with no exact finite protocol.
The set of channels admitting convergence but no almost surely terminating implementation is complete for differences of two lightface analytic sets.
These classifications extend to public measurements.
Two-qubit channels over $\Q(i)$ already separate the models.

We encode a tree by forcing a positive conditional mean at each choice of a natural number.
Any successful protocol yields a branch, even if following it forever has probability zero.
On this family a single protocol attains normalized Choi trace errors $2^{-j}$ under a hyperarithmetic depth bound exactly when the tree has a hyperarithmetic branch.
Deciding whether such a bound exists is $\coan$-complete even when almost sure termination is possible.
For one such channel every hyperarithmetic schedule fails, yet choosing a fresh finite protocol for each accuracy allows a computable depth bound.

For stopping depth $T$, finiteness of $\E\exp(cT^\theta)$ for some $c>0$ defines distinct $\Sigma^0_2$-complete classes as the rational exponent $0<\theta\le1$ varies.
\end{abstract}

\section{Introduction}\label{sec:intro}

Alice and Bob have a finite protocol for simulating a bipartite channel to within a given error.
Just after Alice makes her first measurement, they learn that the allowed error has been halved.
A protocol designed for the smaller error may require a different first measurement. Could they have planned from the outset to meet any tighter tolerance simply by continuing the same protocol?

Suppose the parties can approximate the channel arbitrarily well by local operations and classical communication (LOCC), but no bounded number of rounds suffices for exact implementation.
Can they implement the channel exactly, with a public stopping time that is finite with probability one?
Can they at least agree on a single adaptive protocol whose readouts at successively greater depths converge to the desired channel?
A readout ends the experiment. To continue past a proposed readout, the parties leave their work registers intact.

The need to act on an unknown input is essential here. With no varying input, finite public mixing prepares any separable output state.
For a specified pair of bipartite pure states, Nielsen's majorization criterion decides deterministic conversion \cite{Nielsen}.
A channel, however, must act correctly on every input, including one entangled with an external reference. Any classical records among its outputs are part of the specification.

Even for separable channels, both decisions have the complexity of asking whether a computable tree on the natural numbers has an infinite branch.
In our construction the parties specify a natural number by a string of waits followed by an end symbol. The number of waits gives the next entry of the branch.
A finite approximation can postpone the first end symbol beyond its last step.
How can a channel force the parties to complete an infinite sequence of such choices when almost every run of the protocol stops after finitely many steps?

We first describe how local operations affect passive reference states and use a two-qubit channel to separate convergence from almost sure termination.
We then encode successive choices in these states and show how to recover a branch from an arbitrary implementation.
This will let us relate the time needed for a given accuracy to the sizes of the entries on a branch. We also study the cost of stopping and the corresponding questions for public measurements.

\subsection{Results}

We measure channel error in the full diamond norm. A signature specifies the number of laboratories and their input and output dimensions.
An input consists of a signature and a normalized Choi matrix over $\Q(i)$. The parties may use arbitrary real protocol parameters and a free public random seed. They share no entanglement.

One step is a local instrument whose outcome the acting laboratory broadcasts. We denote by $F_r$ the channels implementable in at most $r$ such steps. We write $F=\bigcup_r F_r$ and $C=\overline F$.
The classes $A$ and $L$ correspond to almost sure termination and convergence on one tree, respectively (\sect{sec:model}).
The separable channels form the class $S$.
All reductions are total computable many-one reductions on finite strings and use no real parameters.

\begin{theorem}[Exact implementation]\label{thm:main}
Membership in $A$ and membership in $L$ are both lightface $\an$-complete.
For some fixed $d$ there is a computable map from indices of primitive recursive trees $T_e\subseteq\N^{<\N}$ to real rational separable channels $\Phi_e$ with local inputs and outputs of dimension $d$ such that
\begin{equation}\label{eq:main}
 \Phi_e\in C\setminus F,\qquad
 T_e\text{ has an infinite branch}
 \ \Longleftrightarrow\ \Phi_e\in A
 \ \Longleftrightarrow\ \Phi_e\in L .
\end{equation}
On the positive instances a finitely branching protocol suffices.
On the negative instances even standard Borel outcomes and convergence along a subsequence of common readout depths are excluded.
\end{theorem}

Thus both problems lie beyond the arithmetical hierarchy even under our two initial guarantees.
Any convention that accepts the positive witnesses and excludes the negative instances in the theorem inherits the same lower bound.
An upper bound also requires a description of the witnesses allowed by that convention.
The dimension $d$ accommodates a universal interpreter and can be large.

Although the two decisions agree throughout this family, $A\subsetneq L$.
The separation in \sect{sec:gap} already holds for a two-qubit channel over $\Q(i)$ and for a real rational channel with one input qubit and three output levels per party.
In both examples a binary protocol converges geometrically. To see the obstruction to stopping, suppose each input is half of a locally prepared maximally entangled pair.
On a set of histories of positive measure, the conditional probability of a specified outcome on each untouched half tends to zero.
The range of the Choi matrix forces these two probabilities to vanish together in any product decomposition.
The same constraint then holds at every finite history of a terminating protocol, up to null sets.
A local step changes at most one probability, so no finite step can be the first at which both vanish.

Allowing a continuum of messages does not alter either class. A finite seed and a uniform bound on the number of outcomes per split suffice (\prop{prop:arity}).

Even for a \emph{single} channel known to admit almost sure termination, how soon can the parties read out a good approximation?
Let $J_\Phi$ denote the normalized Choi matrix of $\Phi$. A process $\mathcal P$ specifies the splits and a possible local readout at every depth.
We write $J_n(\mathcal P)$ for the mean product output at depth $n$ on the Choi probes.
In the next theorem only the upper bound on the readout depths is subject to an effectiveness requirement.

\begin{theorem}[Depth on one protocol]\label{thm:rate}
There is a real rational separable channel $\Phi_*\in A\setminus F$ at the signature of \thm{thm:main} such that
\begin{equation}\label{eq:quant}
 \forall r\in\Hyp\quad \forall\mathcal P\quad
 \nexists\, d_1<d_2<\cdots\quad
 \forall j\ge1\quad
 \begin{cases}
 d_j\le r(j),\\
 \|J_{d_j}(\mathcal P)-J_{\Phi_*}\|_1\le 2^{-j}.
 \end{cases}
\end{equation}
Here $\Hyp$ consists of total hyperarithmetic functions from positive integers to natural numbers. Such functions are computable from iterations of the Turing jump along computable well-orders.
More generally, deciding whether \emph{some} process admits such depths under \emph{some} hyperarithmetic bound is lightface $\coan$-complete, even under the promise $A\setminus F$ at that signature.
Both assertions hold also for diamond error. Independent finite protocols for successive accuracies have a computable depth bound uniform over $C$.
\end{theorem}

In particular, every almost surely terminating realization of $\Phi_*$ has infinite mean depth and lacks a hyperarithmetic tail bound.
The proof begins with a finite test. Can one tree meet the first several deadlines?
For a fixed schedule, compactness turns success for every finite list into a single process meeting all the deadlines.
On the family in the first theorem, a schedule computable from an oracle yields a bound computable from the same oracle on the entries of some branch.
We need only recognize that a number has been completed, even if we cannot determine the exact step at which this happened.
This lets us bound the entries without computing a branch.
A recursive tree with branches but no hyperarithmetic branch gives $\Phi_*$.

\begin{table}[t]
\centering\small
\begin{tabular*}{\linewidth}{@{\extracolsep{\fill}}lcl@{}}
\toprule
Requirement on the channel & Decision problem & Proof\\
\midrule
$F_r$ with $r$ given, or $S$ & decidable & \sect{sec:model}\\
$F$ & $\Sigma^0_1$-complete & \sect{sec:closure}\\
Some finite exponential moment & $\Sigma^0_2$-complete & \sect{sec:cost}\\
Finite expected depth & $\Sigma^0_2$-complete & \sect{sec:cost}\\
Computable tail bound & $\Sigma^0_3$-complete & \sect{sec:cost}\\
Computable finite-list presentation in $A$ & $\Sigma^0_3$-complete & \sect{sec:cost}\\
$A$, or separately $L$ & $\an$-complete & Sections~\ref{sec:model}--\ref{sec:channel}\\
$L\setminus A$ & $D_2(\an)$-complete & \sect{sec:difference}\\
Hyperarithmetic readout schedule & $\coan$-complete & \sect{sec:rate}\\
$C$ & $\Pi^0_1$-complete & Sections~\ref{sec:closure} and \ref{sec:distance}\\
\bottomrule
\end{tabular*}
\caption{Membership on finite descriptions. Each cost condition asks for the existence of an exact almost surely terminating realization. The schedule row allows arbitrary local data and requires convergence on one tree. Only the presentation row requires computable local data.}
\label{tab:degrees}
\end{table}

How much does it help to know that one convergent protocol exists?
In \thm{thm:diff} we construct a second family for which convergence is automatic and almost sure implementation still requires a branch.
Pairing the two families gives the classification of $L\setminus A$.
The membership, difference and depth results extend to measurements with a public classical answer (\sect{sec:classical}).

Table~\ref{tab:degrees} summarizes the decision results. The channel classes satisfy
\[
 F\subsetneq A\subsetneq L\subsetneq C\subsetneq S .
\]
Finite mean depth and a finite exponential moment define different classes with the same decision degree.
For stopping depth $T$, the construction in \sect{sec:moments} distinguishes all rational exponents $0<\theta\le1$ in the requirement that $\E\exp(cT^\theta)$ be finite for some $c>0$.
One channel admits a realization with all polynomial moments finite, yet every realization lacks an exponential moment.
Another admits an exponential moment but no computable finite-list presentation (\prop{prop:present}).

For each rational $0<a<2$, testing equality to $a$ and testing the weak inequality ($\le a$) for distance to $C$ are both $\Pi^0_1$-complete, even in dimensions fixed for $a$.
The reduction uses entangled outputs. The distance itself is computable, so a computable positive gap from the threshold makes comparison decidable.

\subsection{Relation to previous work}

Open Quantum Problems E4 \cite{E4} asks about effective membership in LOCC and its closure.
Chitambar, Leung, Man\v{c}inska, Ozols and Winter \cite[Sec.~2.2]{CLMOW} distinguish linked refinements of instruments from arbitrary sequences of approximations.
We compare their definitions with ours in \sect{sec:model}.
The width bounds and decompositions of Cohen \cite[Thm.~3]{CohenWidth} and Leung, Winter and Yu \cite[Thms.~1 and 4]{LWY} address how many outcomes the parties need at each step.
Cohen's bound is the square of the Kraus rank.
For standard Borel histories and alternative truncations we compress a protocol by preserving a sum of readout errors.
To enforce deadlines we must retain the joint vector of readouts at several depths.

Unbounded depth arises in several different ways.
Chitambar \cite{Chitambar} exhibited transformations of a specified three-qubit state that require unbounded communication.
Cohen's repeating two-qubit protocol \cite[Sec.~III]{CohenRepeat} can run arbitrarily long but stops almost surely. Our two-qubit channel precludes even this form of termination.
Necessary conditions for exact implementation and for approximation of channels and instruments appear in \cite{CohenExact,CohenApprox}.
A three-party example \cite[Thm.~1]{Limits} separates pure-state conversion by linked instruments from conversion in the closure.
For prescribed channels, the low-dimensional examples of \cite[Thm.~1.1]{Fourth} rule out any single continuing tree, although independent protocols achieve optimal error of order $n^{-4}$ at depth $n$.
Our small example separates two ways of using a single tree. In the decision problems the input is a rational channel and the protocol is unknown. Verification of a given protocol is studied in \cite{Chang}.

The closest computational antecedent is the result of DFR \cite[Thm.~1 and Cor.~2]{DFRfinite} on finite-round undecidability and $\Sigma^0_1$-completeness for real algebraic instruments and locally flagged channels in fixed dimensions.
There even the nonhalting instances admit almost surely terminating protocols.
We draw on DFR's passive reference marginals, directed incidence graph, variance argument, two auxiliary selectors and prescription of output blocks \cite[Lemmas~3--5, 7--11 and 13--16]{DFRfinite}.
We give the arguments we need in full. Rational Gram factors replace algebraic square roots in the channel.
For the closure problem we also analyze a deterministic variant with the halting terminals deleted, where the obstruction must survive approximation by unrelated trees.
To obtain \eq{eq:main} we must exclude even almost sure termination on negative instances.

Aumann and Hart \cite[Thms.~4.3 and 4.7, Example~5.5 and Prop.~5.6]{AH} studied almost surely finite hitting, convergence and nonclosed attainability for bi-martingales.
Related formulations involve posterior distributions in private sampling, separately convex hulls and functional rank-one convex hulls.
Zyskind encodes computation with prescribed terminal laws in finite sampling \cite{Zfinite} and separates exact almost sure sampling from instance-dependent positive error by a fixed automaton construction \cite{Zeventual}.
Further results concern rank-one convex hulls and rational transition probabilities \cite{Zhull,Zrat}.
We adapt the exit table, splitting identity and growth potential of \cite[Secs.~3--5]{Zstat}.
In particular, the estimate in \eq{eq:growth} adapts the linear forms in Lemma~5.1 of that work.
We derive a marked version of the earlier construction in \sect{sec:comparison}.
Here the geometry must force strict positivity of a \emph{conditional mean} at each of infinitely many choices, all for a single rational channel specified independently of those choices.

For independent approximation, DFR \cite[Thm.~1 and Cor.~3]{DFRapprox} gives an algorithm for diamond distance and stronger round bounds than the elementary estimate we prove here.
Two papers in the preprint collection maintained by D.~Cifuentes, \cite[Thm.~4.1]{Herald} and \cite[Thm.~1.1]{Diamond}, give exact heralded implementation with a depolarizing failure branch and a uniform inverse-linear error bound for independent approximation, respectively.
Exact turn counts on a rational family appear in \cite[Thm.~7.1]{Turns}.
Depolarization can destroy the input. In our threshold argument (\sect{sec:threshold}), equality in a separability bound forces the failure branch to implement the \emph{identity} channel. The parties can then try again with the same input.

\subsection{Why the reduction needs a test for strict positivity}

A branch of a tree on $\N$ may have arbitrarily large entries.
The encoding by waits and an end symbol admits one extra possibility. The computation could wait forever without completing even its first number.
If the physical protocol has a fixed positive chance to stop at each instruction, it will still terminate almost surely.

To rule out this behavior we associate a fresh scalar $w\in[0,1]$ with each choice.
One branch of the protocol tests the scalar while another proceeds with the computation.
The test forces the initial conditional mean to be positive, with no uniform lower bound.
Whenever the end symbol has positive weight, we can follow that successor. Otherwise a wait doubles the mean to $2w$. Repeated doubling must eventually make an end possible.
The output flags force every implementation to enter the computation with positive probability.
We recover a sequence of attainable mean configurations even when the probability of following the whole sequence in a physical run is zero.

\section{Public histories and laws of protocols}\label{sec:model}

Our description of a protocol keeps track of what a public message reveals about a passive reference.
This gives us bounded martingales even when the laboratories retain private quantum memories and the messages range over a continuum.

For $k$ laboratories let $d_i,e_i$ denote the local input and output dimensions, with $D=\prod_i d_i$, $E=\prod_i e_i$, and $d=\max_i d_i$.
In each laboratory we prepare a unit maximally entangled vector on the input and a passive reference.
Applying the channel to the product of these probes gives $J_\Phi$, ordered by laboratory.
A valid Choi matrix is positive semidefinite with joint reference marginal $I/D$.
These conditions are decidable, and we reject invalid encodings in all membership problems.

\subsection{Reference states and local operations}

The public history records the initial public seed and all public outcomes, including any the protocol subsequently forgets.
Private memories and local randomness can remain private.
A split is a local instrument whose outcome the acting laboratory broadcasts. Both the outcome space and the seed space may be standard Borel, with measurable choices of kernels.
In the filtration generated by the public history, the next actor, the decision to stop and any proposed readout at depth $n$ are $\F_n$-measurable.
Independent public choices may come from the seed or accompany an outcome.
Local initialization and final local processing are free.

\begin{lemma}[Reference description]\label{lem:split}
On the probes, a public protocol gives a process of reference densities
$R_n=(R_n^1,\ldots,R_n^k)$ starting at $R_0^i=I/d_i$.
With $\F_n$ the public past and $I_n$ the next actor, one has
\begin{equation}\label{eq:mart}
 R_{n+1}^i=R_n^i\ \text{on }\{I_n\ne i\},\qquad
 \E[R_{n+1}^i\mid\F_n]=R_n^i .
\end{equation}
A local readout at time $n$ gives a product of densities $U_n^i$ on reference and output, with $\Tr_{\rm out} U_n^i=R_n^i$.
Conversely, these splits and any such readout are implementable.
\end{lemma}

\begin{proof}
Conditional on the full public history, the state of the probes and local memories factors across laboratories.
Indeed, this is true initially, and each outcome changes only the acting factor.
Averaging over the outcomes gives a trace-preserving operation, so the acting laboratory's passive marginal is unchanged in mean.
This is the split representation of \cite[Lemma~3]{DFRfinite}.

Conversely, the acting laboratory needs only a purification of its current reference state.
With the convention $\operatorname{vec}(X)=\sum_{j,l}X_{jl}|j\rangle|l\rangle$, we use $\operatorname{vec}(\sqrt a)$ for the purification of $a$.
For a split $a=\sum_y p_y a_y$ the operators on the work register satisfy
\[
 M_y^{\mathsf T}=\sqrt{p_y}\,(\sqrt a)^+\sqrt{a_y},
 \qquad
 \sqrt a\,M_y^{\mathsf T}=\sqrt{p_y}\sqrt{a_y},
\]
where $+$ denotes the Moore--Penrose inverse. For $p_y>0$ the range of $a_y$ is contained in that of $a$.
Thus $\sum_y M_y^*M_y$ is the transpose of the support projection of $a$.
A Kraus operator with the complementary projection as its effect completes the instrument.
It vanishes on the occupied support, so we can include it in an existing outcome without increasing the arity. A listed outcome of weight zero has $M_y=0$ in the formula above.

For a kernel $\nu(\dd y)$ the same formula without $\sqrt{p_y}$ gives a Kraus density relative to $\nu$.
The trace against the projection onto $\ker a$ is nonnegative with integral zero. This gives the range inclusion almost everywhere, and integration gives completeness.
For a readout, a purification of the desired extension is related to the current purification by an isometry on the occupied support. A partial trace then gives the extension.
Matrix functions on rank strata and basis completion in a fixed coordinate order make these choices Borel.
\end{proof}

A consequence we will use repeatedly is that every separately affine function of the references is a bounded martingale.
This includes products of affine coordinates from distinct laboratories. Products within one laboratory need not be martingales.
We have convergence almost surely and in $L^1$, and optional sampling applies even when a stopping time $\tau$ can be infinite.
Indeed, with the value at infinity defined by the limit, bounded convergence applies to the variables sampled at $\tau\wedge n$.
Conditional Jensen gives a submartingale for any continuous separately convex function. If it is nonnegative and zero at the limit, it vanishes at every finite time.
The same arguments apply to bounded processes in signed affine coordinates satisfying \eq{eq:mart}.

We can now state the two ways of extracting a channel from the public history.

\begin{definition}[Almost sure termination]\label{def:A}
A channel belongs to $A$ if one protocol has a public stopping time $T$ with $\Pw(T<\infty)=1$ on the probes and
\[
 \sum_{n=0}^\infty \E\Big[\one_{\{T=n\}}\bigotimes_i U_n^i\Big]=J_\Phi .
\]
Each summand is positive and the traces sum to one. The event $T=\infty$ contributes no output.
After stopping we repeat the final data without further cost.
A bound $T\le r$ on every branch gives $F_r$.
\end{definition}

\begin{definition}[Consistent readouts]\label{def:L}
A channel belongs to $L$ if one process of splits has a strictly increasing sequence of integer depths $n_j$, common to the entire experiment, for which
\[
 J_{n_j}=\E\Big[\bigotimes_i U_{n_j}^i\Big]\longrightarrow J_\Phi
 \quad\text{in trace norm}.
\]
The $U_n^i$ are \emph{alternative truncations}. Reading at $n$ would end the protocol. To continue past $n$, the parties keep the unmeasured work registers and apply the prescribed next split. The readout may depend on the public history at $n$. The integer $n_j$ is deterministic, independent even of the public seed. Convergence concerns the mean channels. No output is assigned by inspecting a completed infinite history.
\end{definition}

The Choi and diamond topologies agree in finite dimensions, with explicit inequalities in \sect{sec:distance}.
To see why testing on the probes suffices even for termination, let $B$ be a finite-history event and $E_B$ its input effect.
For an arbitrary input with reduced density $\sigma$, possibly entangled with an outside reference,
\[
 \Pw_\sigma(B)=\Tr(E_B\sigma)\le \Tr E_B=D\Pw(B).
\]
Monotone convergence extends the inequality from the cylinder algebra to the history sigma field. Probe-null events are therefore null on every input, and a positive Choi contribution of trace zero is the zero operation.
With continuous messages every individual transcript may have probability zero. We can discard only a measurable exceptional \emph{set} of measure zero.

At a common depth $n$ we can decompose the final Choi matrix of a protocol in $A$ into its stopped sum through $n$ and a remaining contribution of trace $\Pw(T>n)$.
Truncation replaces that contribution by another positive matrix of the same trace.
Thus every valid readout of the live histories gives normalized Choi trace error at most $2\Pw(T>n)$, even though the stopping time can vary from path to path.
This proves $F\subseteq A\subseteq L\subseteq C\subseteq S$, where the last inclusion uses compactness of the separable states.

\subsection{Finite compression}

At bounded depth we can decide membership by keeping just enough information about each child to reconstruct the output and the split that produced it.

\begin{proposition}\label{prop:width}
Membership in $F_r$, uniformly in $r$, and in $S$ is decidable.
In $F_r$ one may bound each split's arity by $1+d^2+(DE)^2$ and the size of the initial seed by $1+(DE)^2$.
\end{proposition}

\begin{proof}
At depth zero the graph relating reference tuples to conditional outputs is the compact image of the product extension relation.
For a fixed next actor, the induction step preserves the averages of the child's active reference and its entire conditional output matrix.
Their real dimensions sum to at most $d^2+(DE)^2$, and the inactive references stay fixed.
By induction the child relation is compact. Carath\'eodory's theorem therefore gives the stated bound even for a probability integral over a compact fiber.
The resulting finite mixtures again form a compact relation, as does the finite union over actors.
At the root we need only the outgoing matrix. This last convex hull makes $F_r$ convex.
The constraints are semialgebraic in the real and imaginary parts, so quantifier elimination over real closed fields decides membership.

For $S$ the same convexity argument bounds the number of product densities in a decomposition subject to the global trace constraint.
Each product summand, with its scalar absorbed in one factor, represents a product of completely positive maps. Only the sum must preserve trace.
\end{proof}

\subsection{Coding arbitrary public outcomes}

When the seed and the messages take only countably many values, coding the tree gives an analytic upper bound directly.
A lightface analytic predicate consists of an existential function quantifier followed by an arithmetical predicate, which uses only number quantifiers.
By pairing, a single real can encode a countable family of sequences.
For a countably branching protocol it can therefore specify every node, actor, probability, stopping decision and matrix, using fast Cauchy names.
Countable sums of bounded weighted data, the vanishing of the tail probability and convergence of the mean outputs can all be tested arithmetically in this code.
Finite branching requires only finite child lists.
With a nonatomic first message there may already be uncountably many histories at depth one. We encode their joint law instead.

\begin{lemma}[Path laws]\label{lem:law}
A single process with standard Borel public outcomes is represented, for all its finite readouts, by a probability law on a fixed compact metrizable product space.
The laws satisfying the local constraints are weakly closed, and their conditions are arithmetical in a real code.
Both $A$ and $L$ are lightface analytic.
\end{lemma}

\begin{proof}
At time $n$ we record $(R_n,I_n,U_n,B_n)$, where $U_n$ lists the potential readouts and $B_n$ is a stop bit.
The matrix coordinates lie in closed bounded real boxes and the discrete coordinates in finite alphabets.
Unused depths may carry arbitrary valid readouts. In the limit model the stop bit may remain zero.
The initial references must be maximally mixed. The density and reduction constraints, the inactive equations of \eq{eq:mart} and constant padding after stopping are also closed support conditions.
For each real matrix coordinate and rational polynomial $p$ in the recorded past through $n$, the active condition is
\begin{equation}\label{eq:cyl}
 \int p\,\one_{\{I_n=i\}}\,(R_{n+1}^i-R_n^i)\,\dd\mu=0 .
\end{equation}

Discrete indicators are polynomials on the finite alphabets.
Polynomial density in the continuous functions and uniqueness of finite signed measures give the full conditional equations.
In particular, the chosen actor and the current readouts are included in the past before the next increment.
Each integral in \eq{eq:cyl} is continuous in the law. Projecting a protocol to this past preserves the equations by the tower property.

Conversely, successive disintegration over the recorded past gives the kernels of a protocol.
The initial nonreference data can come from public randomness.
Given the past, the actor implements the kernel of the \emph{whole next tuple} by \lem{lem:split} and broadcasts it. The other laboratories keep their purifications.

For each $n$ the pasts where this kernel violates a conditional equation or an almost sure support condition form a Borel null set.
There the parties may stop with a fixed local output, or continue by identity splits in the limit model.
On an exceptional null set of next outcomes the Kraus density can be set to zero.
Induction preserves each finite history law, and the union of the exceptional events is still null.
All choices depend only on the past. The Borel kernels need not be computable, since the effectiveness condition in \thm{thm:rate} concerns only the depth bound.

To code the law it suffices to give the integrals of all rational cylinder polynomials.
The code must satisfy rational linearity, normalization and positivity on polynomials nonnegative on their finite boxes and alphabets.
Real quantifier elimination decides which polynomials qualify.
The resulting functional is bounded by the uniform norm. It extends by density and defines a probability measure by the representation theorem for positive functionals.
Integrals of squares test almost sure polynomial equalities. For inequalities we integrate the negative parts using effective uniform polynomial approximations on bounded intervals.
All local conditions thus use only number quantifiers.

For $A$ we also require $\Pw(B_n=0)\to0$ and convergence of the mean product readout restricted to $\{B_n=1\}$ to $J_\Phi$.
For $L$ the code includes the common increasing sequence of readout depths, and we test convergence along it.
Both tests are arithmetical relative to the code. Weak closedness here concerns the local conditions alone. Almost sure termination imposes a further limit condition.
\end{proof}

\subsection{Removing nonatomic messages}\label{sec:arity}

Do arbitrary outcome spaces enlarge $A$ or $L$?
The width bounds of \cite{CohenWidth,LWY} suggest retaining conditional output matrices.
For a process that may continue forever, however, there need be no final output matrix at a leaf. The conditional mean of a limiting readout will serve in its place.

\begin{proposition}\label{prop:arity}
In either $A$ or $L$ one can bound the seed size and every split arity by
$2+d^2+(DE)^2$. In $L$ one can arrange convergence along the full sequence of depths, $J_n\to J_\Phi$.
\end{proposition}

\begin{proof}
We first treat $L$. The argument for $A$ must also preserve termination and will follow from \lem{lem:cost}.
For a reference tuple $a$ let $K(a)$ be the convex hull of all product readouts at $a$.
Finite-dimensional convexification gives a compact graph for $K$.
Moreover $K$ varies continuously in Hausdorff distance. Indeed, a channel on the work register of the canonical purification produces any given local extension.
Trace contraction and uniform continuity of the square root bound the change in the extension when we apply the same channel at a nearby reference.
The estimate passes to products and mixtures.

Along successful depths the joint laws of the references and local readouts admit a weak subsequential limit.
Its first marginal is the law of the almost sure limit $R_\infty$.
The extension constraints are closed and the mean product in the joint limit is $J_\Phi$.
Disintegration gives a Borel version of the conditional mean product readout, with $Z(a)\in K(a)$ almost everywhere.
Back on the original probability space we have
\[
 Z_n=\E[Z(R_\infty)\mid\F_n],\qquad
 \E Z_n=J_\Phi,\qquad
 \epsilon_n=\dist_1(Z_n,K(R_n))\longrightarrow0
\]
almost surely and in mean, by martingale convergence to $Z(R_\infty)$ and continuity of $K$.
In particular there are deterministic depths $n_j$ with $\sum_j\E\epsilon_{n_j}\le1$.

The advantage of summing these errors is that compression now requires just one extra real coordinate.
At a finite horizon we retain the references, actors and the auxiliary matrix martingale $Z_n$ with values in the compact space of densities.
Its initial mean must be $J_\Phi$ and the expected sum of the selected errors through the horizon must be at most one.
At a split we preserve the child's active reference, its matrix $Z_{n+1}$ and the conditional sum of its remaining errors. The current error is already determined at the parent.
The sum at each fixed horizon is bounded and continuous, and all local equations are closed.
Backward convexification as in \prop{prop:width} therefore gives the stated arity, also at the seed.
With constant valid data on zero-weight children, compactness on finite prefixes gives a single tree satisfying all the bounds.
Here we use nonnegativity of the costs and the uniform arity bound. In particular $\E\epsilon_{n_j}\to0$ on this tree.

At each node of a selected depth there is a closest mixture in $K(R_{n_j})$.
An extra public split leaving the references unchanged selects one of its at most $1+(DE)^2$ terms.
The parties ignore this choice if they continue. Reading at this point costs at most $\E\epsilon_{n_j}$ in trace error, which suffices for $L$.

In fact both martingales converge on the compressed tree. By continuity the distance to the readout set has an almost sure limit, necessarily zero by bounded convergence along $n_j$.
We can now insert the extra split at every depth.
For a truncation just before such a split, the parties apply the previous local readout channels, with the previous mixture index, to their new purifications.
The additional mean trace error tends to zero by the same continuity estimate, since $R_{n+1}-R_n\to0$ almost surely.
These readouts leave continuing paths untouched.
\end{proof}

The extra splits may change the readout depths. For prescribed deadlines we will instead retain the entire vector of requested outputs (\sect{sec:rate}).

\subsection{Linked instruments}

In the countably described convention of \cite[Sec.~2.2]{CLMOW}, each refinement applies a conditional one-way instrument and then groups the outcomes.
The parties can keep the finer record before each coarse-graining and use the grouping map to decide the next operation.
Reading the output at each stage and forgetting the auxiliary record gives compatible prefix operations as in Definition~\ref{def:L}.
A real can also code the local maps, groupings and convergence tests directly.

For the positive instances of \thm{thm:main}, let $D_i$ be the local input dimension before padding and $E_i$ the entire flagged output dimension.
A local direct sum $\mathbb C^{D_i}\oplus\mathbb C^{E_i}$ accommodates the live purification in the first summand and completed outputs in the second.
For a square signature the parties first compress the padded input to the original $D_i$-dimensional input by \eq{eq:pad}. The first instrument can broadcast the finite initial random choice.
Every extension acts identically on completed branches.
On a live branch the next split either leaves a new purification in the first summand or writes the final extension in the second. A separate local finishing step is possible at each level.
Forgetting the transcript at a truncation leaves the completed blocks and a remainder of vanishing trace.
These finitely branching witnesses thus give linked instruments on a fixed enlarged signature.
The comparison establishes the decision degree without requiring the infinite protocol classes to coincide.

\section{Convergence without almost sure termination}\label{sec:gap}

Can the parties achieve more by allowing a protocol to run forever on a set of positive probability?
Aumann and Hart \cite[Example~5.1 and Prop.~5.2]{AH} give alternating splits approaching a point that cannot be reached in finite time.
The same curves appear in \cite[p.~2]{Limits} with an additional test that forces a finite visit.
Here convergence to the point is precisely what makes the protocol possible.
The difficulty is to exclude a different protocol that avoids the point altogether.
We impose linear relations on two families of exit vectors so that the obstruction holds for every product decomposition of the Choi matrix.

\begin{theorem}\label{thm:gap}
There is a separable channel in $L\setminus A$ with one input qubit and one output qubit at each of two laboratories and Choi entries in $\Q(i)$. With three output levels per party the entries can all be real rational. In each case a binary protocol converges geometrically, even when the live registers themselves are read as outputs.
\end{theorem}

\begin{proof}
In each cycle Alice and then Bob have a chance to exit. On the remaining path both reference states approach the same pure state.
We put the reference index first and write $[v]=vv^*$ without normalizing.
With $q=3/4$ the local exit and live vectors are
\[
 a(s)=\tfrac{\alpha s}{\sqrt2}(H\otimes I)(e_0+s e_3),\qquad
 b(s)=\tfrac3{\sqrt2}(H\otimes I)(e_0+s e_1+s^2e_2).
\]
The local vectors $e_i$ are linearly independent, with $e_0=|00\rangle$. In both examples $e_0,e_1$ have reference index zero and $e_2,e_3$ have reference index one. The two possible choices of the data are
\[
\begin{array}{c@{\quad}cc}
\toprule
 &\text{qubit output}&\text{three output levels}\\
\midrule
3e_1&4\mathrm i|00\rangle+7|01\rangle&4|01\rangle\\
3e_2&|11\rangle&5|12\rangle\\
e_3&(37|10\rangle+16|11\rangle)/260&(25/16)|11\rangle\\
\alpha^2&455/16&7\\
H&\begin{pmatrix}1/5&-7/5\\0&1\end{pmatrix}&I/5\\
\bottomrule
\end{array}
\]
For $R(s)=\Tr_{\rm out}[b(s)]$ the parameters give the identities
\begin{equation}\label{eq:live}
 R(1)=I/2,\qquad R(s)-R(qs)=\Tr_{\rm out}[a(s)].
\end{equation}
Indeed $R(s)=H D(s)H^*/2$, where the two choices of $D(s)$ are respectively
\[
 \begin{pmatrix}9+65s^2&7s^3\\7s^3&s^4\end{pmatrix},\qquad
 \operatorname{diag}(9+16s^2,25s^4).
\]
For the first, the upper triangle of $D(s)-D(qs)$ is
$(455/16)s^2(1,37s/260,(37^2+16^2)s^2/260^2)$.
For the second, the diagonal is $7s^2(1,625s^2/256)$.
The imaginary coefficient in the first construction eliminates the linear term in the upper left entry while keeping both output levels available.

Equation~\eq{eq:live} is an unnormalized split. Each child's probability is the ratio of its trace to the parent trace. Normalizing gives the corresponding states.
In cycle $j\ge0$, with $s=q^j$, Alice splits first.
If she exits, the parties finish with $a(s),b(s)$. Otherwise Bob makes the same split of his $R(s)$.
His exit gives $b(qs),a(s)$. If neither exits, both have $R(qs)$ and the next cycle begins.

Let $\omega=e_1/\|e_1\|$. Since $R(0)=(9/50)|0\rangle\langle0|$, the probability of remaining in the protocol tends to a positive limit. The limiting contribution of the live registers is the first term of
\begin{equation}\label{eq:small}
 J=\left(\tfrac9{50}\right)^2[\omega\otimes\omega]+
 \sum_{\substack{j\ge0\\s=q^j}}\Big([a(s)\otimes b(s)]+[b(qs)\otimes a(s)]\Big).
\end{equation}
The two exit marginals sum to $R(s)^{\otimes2}-R(qs)^{\otimes2}$.
Hence $J$ has joint reference $I/4$. It is separable by closedness. Each entry of the summand is a polynomial in $s$ with zero constant term, over the indicated field. Summing $s^h$ gives $1/(1-q^h)$ for $h>0$, and $[\omega]$ is rational over the same field.

To obtain this limit by actual readouts, each party maintains a live purification $c(s)$ of $R(s)$ satisfying $c(s)=(3/\sqrt{50})\omega+O(s^2)$ in norm.
Its reference-zero row can be taken in the fixed output direction of $\omega$ with length $\sqrt{R(s)_{00}}$.
Positivity allows us to complete the other row, whose length is $\sqrt{R(s)_{11}}=O(s^2)$.
After $j$ cycles the live contribution is $[c(s)\otimes c(s)]$. Its trace-norm difference from the first term of \eq{eq:small} is $O(s^2)$, and the omitted exits have total trace $(\Tr R(s))^2-(9/50)^2=O(s^2)$. The same estimates hold after the first split of a cycle.
By \lem{lem:split} the acting party can perform the split on its purification. On exit the other party can change its purification in response to the message.
The parties leave completed outputs unchanged. After local initialization the live registers themselves thus serve as readouts.

It remains to show that \emph{every} implementation must account for the limiting mass.
The independent vectors $f_i=(H\otimes I)e_i$ give local coordinates in which $\omega$ is proportional to $f_1$.
The range of $J$ lies in the span of the vectors in \eq{eq:small}.
Comparing powers of $s$ in the two exit families shows that every product $u\otimes v$ in this span satisfies
\begin{align*}
 u_0v_1=u_3v_0,\qquad &u_0v_2=u_3v_1,\\
 u_1v_0=q u_0v_3,\qquad &u_2v_0=q u_1v_3,\qquad
 u_1v_2=u_2v_1=0 .
\end{align*}
Here the first exit uses rows $0,3$ and columns $0,1,2$, and the second uses rows $0,1,2$ and columns $0,3$. The extra line $f_1\otimes f_1$ leaves the relations intact. In fact each exit family spans its four coefficient vectors by polynomial interpolation. The two spans meet just in the line through $f_0\otimes f_0$, so adding the limiting line gives rank eight.

The local reference probability of $|1\rangle$ vanishes exactly when the coefficients with indices $2,3$ are zero, since $H$ is upper triangular and invertible. Suppose $u_2=u_3=0$ and $u\ne0$. The relations give $v_2=0$ and $u_1v_3=0$. If $v_3\ne0$, then $u_1=0$ and $u_1v_0=q u_0v_3$ forces $u_0=0$, a contradiction. Conversely, if $v_2=v_3=0$ and $v\ne0$, we have $u_2v_0=u_2v_1=0$ and $u_3v_1=0$. If $u_3\ne0$ then $v_1=0$ and $u_0v_1=u_3v_0$ gives $v_0=0$, again impossible. Thus the two reference probabilities vanish together. Moreover $u_1v_1\ne0$ forces $u_2=v_2=0$, then $u_3=v_3=0$.

For a supported product density, every pair of local eigenvectors with positive eigenvalues gives a product vector in the range.
If one eigenvector has zero reference probability, pairing it with all eigenvectors of positive weight on the other side forces the same zero there. Reversing the roles then gives zero for both entire factors.
In particular this happens if even one pair has $u_1v_1\ne0$.

Now suppose an almost surely terminating protocol produces $J$.
By positivity, almost every terminal product density is supported on its range.
Each of the two reference probabilities is a bounded nonnegative martingale.
Its conditional mean vanishes precisely when its terminal value vanishes almost surely given the history.
The two means must therefore vanish together at every finite time, up to a null set.
Both start at $1/2$, and only one can change per split. Neither can reach zero in finite time.

The linear functional extracting coefficient $(1,1)$ in the product basis now gives a contradiction.
We extend it by zero on the orthogonal complement of the span of that basis.
Its squared modulus has strictly positive expectation on $J$ by the first term of \eq{eq:small}, yet it vanishes on every possible finite terminal product vector.
\end{proof}

The basis used to test the range need not be orthogonal. The test is applied to the Choi matrix in the proof and requires no physical access to a reference.

\section{Testing strict positivity with finitely many terminals}\label{sec:guard}

The two-qubit example exploits the possibility of approaching a point without reaching it. In encoding a natural number we face the reverse problem.
We need a test that succeeds from arbitrarily small positive starting values but fails from zero, even if the parties need only converge.
There is a further requirement. Only part of the probability mass will enter the test, and we must be able to leave the rest at the origin.

We work with a two-party split process in signed coordinates.
Alice controls a marker $m$ and the even coordinates of $x=(x_0,\ldots,x_5)$. Bob controls the odd coordinates.
Indices are cyclic modulo six, with unit vectors $e_i$.
The terminal set $T$ consists of 37 points with marker zero and three with marker one. Unspecified coordinates vanish.
\[
\begin{array}{cll}
\toprule
m & x & \text{choices}\\
\midrule
0 & e_i+v e_{i+1}-2 e_{i+2} & i\in\mathbb Z/6,\quad v\in\{0,1\}\\
0 & a e_i+b e_{i+1} & i\in\mathbb Z/6,\quad a,b\in\{1/4,1\}\\
0 & -e_1 &\\
1 & e_0-e_1 &\\
1 & v e_1 & v\in\{0,1\}\\
\bottomrule
\end{array}
\]
The growth step has a two-dimensional antecedent in Zyskind's posterior construction \cite[Secs.~3--5]{Zstat}.
Allowing the origin as an additional limit in the converse will let us stop the computation at ordinary crossings while retaining the entire continuation on a side edge.

\begin{lemma}[Strict positivity]\label{lem:guard}
For $0<t\le1/5$ a finite split tree from $(t,t e_0)$ ends in $T$, with a bound on its coordinates independent of $t$.
For a bounded one-party-at-a-time martingale starting at $o=(0,0)$ with limit in $T\cup\{o\}$ almost surely, the probability of a limit in $T$ is zero.
\end{lemma}

\begin{proof}
The first two splits isolate a pair of equal positive coordinates with marker zero.
For $s=t/(1-t)$, Bob moves $x_1$ to $-1$ with probability $t$ and to $s$ otherwise.
At $-1$, Alice sets $(m,x_0)$ to $(1,1)$ with probability $t$ and to $(0,0)$ otherwise.
At $s$, she chooses $(1,0)$ with probability $t$ and $(0,s)$ otherwise.
The means are correct since $(1-t)s=t$.
At $(1,0)$ Bob interpolates $s$ between 0 and 1.
This leaves only the marker-zero pair $s e_0+s e_1$, of probability $(1-t)^2$.

For $a<1/4$ the owner of $i$ uses the split
\begin{equation}\label{eq:grow}
 a e_i+b e_{i+1}
 =a(e_i+b e_{i+1}-2 e_{i+2})
 +(1-a)(b e_{i+1}+g(a)e_{i+2}),\qquad
 g(a)=\frac{2a}{1-a}.
\end{equation}
Coordinates $i$ and $i+2$ have the same owner. On the first outcome the other party interpolates $b$ between 0 and 1.
Two successive continuation moves from an equal pair give the next equal pair with value $g(a)$.
Until the first crossing of $1/4$, the value after $j$ pairs is
\[
 g^{\circ j}(s)=\frac{2^j t}{1-2^j t}.
\]
The crossing occurs at the least $j$ with $5\cdot 2^j t\ge1$, including $j=0$ if $t=1/5$.
A genuine crossing gives a value below $2/3$. At this point the parties can independently interpolate between the endpoints of $[1/4,1]$.

For the converse we bound how fast the two triples of coordinates can grow together. The same estimate will later distinguish stopping costs.
We write $x^{\rm ev}=(x_0,x_2,x_4)$, $x^{\rm od}=(x_1,x_3,x_5)$, and let $x^{\mathrm{opp}(i)}$ denote the triple of parity opposite to $i$.
Following the linear-form argument of \cite[Lemma~5.1]{Zstat}, we define
\begin{align}
 \mathcal{V}(x)&=\|x^{\rm ev}\|_1\|x^{\rm od}\|_1,\qquad
 L_{i,+}=5x_{i-1}+x_{i+1},\qquad L_{i,-}=x_{i-1},\notag\\
 \mathcal{B}(x)&=\sum_{i=0}^5\sum_{\delta=\pm1}(\delta x_i)_+
      \big(\|x^{\mathrm{opp}(i)}\|_1-L_{i,\delta}\big)_+ .
 \label{eq:barrier}
\end{align}
Here $i$ runs over all six indices, the sign selects the form, and $a_+=\max(a,0)$.
The potential $\mathcal{B}$ is nonnegative and separately convex. It vanishes on both axes, meaning that one entire triple is zero, and at every marker-zero terminal. For instance at $e_i+v e_{i+1}-2e_{i+2}$ the three relevant forms give $v,3,v$, the opposing norms. At a positive adjacent pair they give $b,5a$, which dominate $b,a$. On marker-one terminals $\mathcal{B}\le2$.

For any bounded process with limit $x_\infty$,
\begin{equation}\label{eq:growth}
 \E \mathcal{V}(x_{n+1})\le5\E \mathcal{V}(x_n)+\E \mathcal{B}(x_\infty).
\end{equation}
To see this, we expand the product of norms as a sum over the fixed indices $i$ and both signs.
In each term of $\mathcal{V}(x_{n+1})$ the moving norm is bounded by the corresponding linear form plus its positive excess.
The multiplier is known before the split, and the form has conditional mean equal to its present value, at most five times the present moving norm.
The excess terms sum to at most $\mathcal{B}(x_{n+1})$. Conditional Jensen and bounded convergence bound its expectation by the terminal expectation.

Starting at $o$ the nonnegative terminal marker has mean zero, so it vanishes. Thus $\E \mathcal{B}(x_\infty)=0$ and \eq{eq:growth} keeps $\mathcal{V}$ zero throughout. At the limit every allowed marker-zero point on the axes other than $o$ has coordinate sum $-1$. The expected sum is zero, proving the claim.
\end{proof}

The obstruction depends on the history of the splits. In fact there is a law on the terminals with all the required first and mixed moments.
For each $i$ we start with mass $1/8$ at $e_i+e_{i+1}/3-2e_{i+2}$ and mass $1/24$ at $e_i+e_{i+1}$, both with marker zero.
We then distribute the first mass between its two endpoints with weights $1/12$ and $1/24$.
The resulting law on $T$ has total mass one.
Each first moment is $(-1+1/3)/8+2/24=0$.
Each adjacent product has mean $(1/3-2/3)/8+1/24=0$, and the antipodal products vanish.
Thus every mixed product of one coordinate from each party has the same mean as at $o$. The lemma nevertheless excludes this law.

\subsection{Comparison with the two-plane construction}\label{sec:comparison}

A second marked test follows directly from the geometry of \cite{Zstat}.
It clarifies the role of the extra terminals in \lem{lem:guard}.
Here Alice controls $x\in\R^2$ and the marker, and Bob controls $y\in\R^2$.
For $i=0,1$ let $j=1-i$ and $w_i=e_j-2e_i$.
The marker-zero terminals include the eight exit pairs of \cite[Sec.~3]{Zstat},
\[
 (w_i,0),\quad (w_i,e_j),\quad (0,w_i),\quad(e_i,w_i).
\]
The other marker-zero terminals are $(a e_i,b e_i)$ with $a,b\in\{1/4,1\}$ for both indices, together with the axis point $(0,-e_0)$.
The marker-one terminals are $(e_0,-e_0),(0,0),(0,e_0)$.
These 20 points give the same conclusion starting at $(m,x,y)=(t,t e_0,0)$.
Indeed the opening splits above, now using Bob's coordinate zero, leave the live pair $(s e_0,s e_0)$.
For $s<1/4$ at an equal pair along $e_j$, we apply the splitting identity of \cite[Sec.~4]{Zstat}
\[
 s e_j=s w_i+(1-s)g(s)e_i
\]
first to Alice, then on continuation to Bob.
On Alice's exit Bob interpolates between $0,e_j$. On Bob's exit Alice interpolates between $0,e_i$.
Continuation gives the equal pair along $e_i$ with value $g(s)$, so the previous stopping calculation applies.

The reverse implication follows from Zyskind's growth potential \cite[Sec.~5]{Zstat},
\begin{align*}
 \sum_{i=0}^1\sum_{\delta=\pm1}\Big[
 (\delta x_i)_+\big(\|y\|_1-\ell_{i,\delta}(y)\big)_+
 +(\delta y_i)_+\big(\|x\|_1-k_{i,\delta}(x)\big)_+\Big],\\[-2pt]
 (\ell_{i,+},\ell_{i,-})=(y_i+5y_j,y_j),\qquad
 (k_{i,+},k_{i,-})=(x_j+5x_i,x_i),
\end{align*}
where the sum runs over both indices and both signs.
Substitution shows that the potential vanishes on the eight exits.
It also vanishes on the added positive pairs since $\ell_{i,+}(b e_i)=b$ and $k_{i,+}(a e_i)=5a$, and on the axes by definition.
Starting at zero, both the marker and this separately convex potential vanish throughout.
With $x_i\ne0$ fixed and $y=0$, the next value $y'$ must satisfy
$\|y'\|_1\le\ell_{i,\operatorname{sign}(x_i)}(y')$.
Since the right side has conditional mean zero, Bob must stay at zero. The $k$ forms give the same conclusion for Alice when the roles are reversed.
The process thus remains on the axes, and the coordinate-sum argument again applies with the origin added.
This deduction changes the terminal set and the starting point of the sampling problem.
We use the six-coordinate form below because it gives both parties the same cyclic indexing.

\section{Encoding a tree on the natural numbers}\label{sec:program}
The test lets us distinguish an arbitrarily long finite wait from an endless one. We now embed it in a computation that checks successive prefixes of a branch.
Two trees enter the construction. The source tree can have infinitely many children at a node, one for each possible next integer. The protocol will implement the choice by successive decisions to wait or to end.

\subsection{A universal family and its counter program}

We need the effective tree normal form with one particular uniformity property. The passage to a primitive recursive tree must preserve the entries of each branch.
For background on indices and the effective hierarchies we refer to \cite{Rogers,Sacks}.

In the existential function definition of a lightface analytic predicate, we put the arithmetical part in prenex form.
We replace each existentially quantified number by a Skolem function of the preceding universal variables. Coding all the functions by one sequence gives a list of oracle checks, total on full oracles for the intended predicates.
For a string of length $k$ the simulator runs the first $k$ checks for $k$ steps, suspending any check that queries outside the string.
A completed failure excludes the string.
Failure persists under extension, and every failure on a full oracle is eventually detected.
Bounded universal simulation makes the tree predicate primitive recursive even for arbitrary check-program indices.
Conversely, a branch witnesses the existential function condition.

We thereby obtain a universal family $W_i(n)$ of lightface analytic predicates, with trees $T_{\langle i,n\rangle}$ whose empty string is always present.
Ill-foundedness in this family is $\an$-complete. Its complement cannot be analytic, since the predicate $i\mapsto\neg W_i(i)$ cannot be any row.
In particular ill-foundedness here is not arithmetical.
Finite branching of the \emph{source tree} would defeat this argument, since for binary trees one need only test for nodes at every depth.

The input is an index, with no oracle for the set of nodes.
Given the syntax of a primitive recursive predicate, we can compile a check for each prefix, including the empty one.
If the empty-prefix check fails, the bounded simulator excludes every sufficiently long string, so no branch survives. We assign an ill-formed program the tree consisting only of the root, making the map total on strings.
For total tree tests the simulation preserves every infinite branch entry by entry, as needed for the depth bounds in \sect{sec:rate}.

A fixed counter interpreter reads the instance index from its initial counters.
At the start vertex $s=B$ a new number begins. At $U$ the interpreter can wait, incrementing a counter and returning to $U$, or end the number, appending it to the stored string and testing the resulting prefix.
Failure leads to a dead vertex. Success resets the counter and returns control to $B$.
After an end the interpreter always returns to $B$ or rejects in finite time.

The interpreter needs only increments, zero-tests with positive decrements, and jumps.
It stores the two sides of a tape as stacks of nonzero digits in a fixed radix, with the scanned symbol in finite control.
Pushing and popping require multiplication and division with remainder by the radix, implemented by loops that transfer units to spare counters.
Thus the number $n\ge1$ of counters and the control graph are independent of the input.

The converse will require a unique orientation for any edge joining two vertices.
We therefore subdivide each instruction edge into a path of length three with two private intermediate vertices.
Only the first edge tests and updates the data. This removes loops, parallel edges and opposed edges, even for self-jumps.
Let $f_B$ denote the unique ordinary edge leaving $B$. We add a side edge $\ell$ from $B$ to a new sink $J$ with no other neighbor.
The edges serve as tags, together with an initial tag $h_0$ incoming only at $s$.
An edge tag is incident to its two endpoints. All tags except $\ell$ are ordinary.

\subsection{Counters, boxes and signed positions}

Counter $c_l$ is represented by the pair $(z_l,u_l)=(2^{-c_l},4^{-c_l})$, which we call its true pair.
We denote the collection of these pairs by $z$. The second entry will let us recognize a true pair even when we have access only to an average.
A further scalar $w$ lies in $[0,1]$ and starts at zero.
The admissible data on each ordinary edge $f$ form a box, initially a unit square per counter and a unit interval for $w$.
The instruction restricts the box and acts on it as follows.
\[
\begin{array}{lll}
\toprule
\text{instruction}&\text{extra restriction}&(z'_l,u'_l)\\
\midrule
\text{increment}&\text{none}&(z_l/2,u_l/4)\\
\text{zero branch}&z_l=1&(z_l,u_l)\\
\text{positive decrement}&z_l\le1/2,\ u_l\le1/4&(2z_l,4u_l)\\
\text{identity or relay}&\text{none}&(z_l,u_l)\\
\bottomrule
\end{array}
\]
Unaffected pairs stay fixed. Each scaling is of the form $(d_f,d_f^2)$ with $d_f>0$, possibly depending on the counter.

At $B$ we require $w=0$ and introduce a fresh coordinate $t\in[0,1/5]$ with $w'=t$.
The first edge of a wait requires $w\le1/2$ and doubles the scalar, $w'=2w$.
The first edge of an end instruction resets it to $w'=0$. Elsewhere $w'=w$.
All updates are affine on their boxes.

Alice's position $X$ consists of blocks $X_h$, one for each tag.
An ordinary block has a mass $\mu_h$, triples $(y_{hl},z_{hl},u_{hl})$ for $l=1,\ldots,n$, and $w_h$.
The side block consists of $\mu_\ell,m,x_0,x_2,x_4$.
Bob has vertex coordinates $\beta_i$ and $b=(x_1,x_3,x_5)$.
The only affine constraints are
$\sum_h\mu_h=\sum_i\beta_i=1$. Negative entries are allowed.
Here $e_i$ is a basis vector for the vertex coordinates $\beta$.
The point $P_h(z,w)$ has mass one in block $h$, with each $y_{hl}=1$ and the indicated data. Its other blocks vanish.
The point $D(t)$ has only the side block, equal to $(1,t,t,0,0)$.
The initial pair is
\[
 a_0=P_{h_0}(z_{\rm in},0),\qquad b_0=(e_s,0).
\]

\subsection{The allowed terminal pairs}\label{sec:terminals}

The compact union $\T$ extends the incidence and counter tests of \cite[Lemmas~7--11 and Prop.~12]{DFRfinite}.
A list at a vertex encodes the possible instructions. On each outgoing edge a matrix test constrains the updated counter data.
At the start of a number, the side edge receives a copy of the fresh $t$ used in the ordinary update.

When Bob is at $(e_i,0)$ for an ordinary vertex $i$, Alice's allowed positions form a finite list $K_i$.
The list contains the following point for every incoming tag $h$, outgoing ordinary edge $f$ and vertex of its box, including the endpoints of the $t$ interval when present.
\begin{equation}\label{eq:lists}
 Q_{hf}=
 \begin{cases}
 2P_h(z,w)-P_f(z',w'),&i\ne B,\\[2pt]
 2P_h(z,0)-\tfrac12 P_{f_B}(z',t)-\tfrac12 D(t),&i=B .
 \end{cases}
\end{equation}
A dead vertex has an empty list. Affineness permits interpolation of the same expression at arbitrary box data by a single Alice split.

A test on edge $f=(i,j)$ places Bob at $(2e_i-e_j,0)$.
For ordinary $f$, Alice has only block $f$, of mass one. The convex test set $G_f$ is given by
\begin{equation}\label{eq:psd}
 N_l=\begin{pmatrix} y_{fl}&z_{fl}\\ z_{fl}&u_{fl}\end{pmatrix}\succeq0,
 \qquad \sum_{l=1}^n\Tr N_l\le2n,\qquad 0\le w_f\le1 .
\end{equation}
There is one terminal label for each endpoint of the $w_f$ interval, with the same allowed matrices at both.
Alice can realize an interior $w_f$ by splitting between the endpoints.
For $\ell$ the two labels are $D(0),D(1/5)$, with convex hull $G_\ell$.

Finally, at the sink $\beta=e_J$ Alice has only her side block, of mass one.
The coordinates $(m,x)$, with $b$ supplying the odd entries, range over the set $T$ of \lem{lem:guard}.

\subsection{From a branch to a protocol}\label{sec:forward}

Given an infinite branch, the parties set $t=2^{-k}/5$ when its next entry is $k$.
This leaves room for all $k$ doublings before the end symbol.
At a configuration with incoming tag $h$, Alice splits equally between $Q_{hf}$ and $P_f(z',w')$ if $i\ne B$.
At $B$ (Figure~\ref{fig:choice}) her weights are $1/2$ on $Q_{h f_B}$, $1/4$ on $P_{f_B}(z',t)$ and $1/4$ on $D(t)$.
Equation~\eq{eq:lists} gives her initial mean, and interpolation in the box completes each list outcome.
On each successor corresponding to $f=(i,j)$, Bob splits according to
\[
 e_i=\tfrac12(2e_i-e_j)+\tfrac12 e_j
\]
with odd entries zero. On the test outcome the true updated pairs give rank-one matrices of trace at most two in \eq{eq:psd}.
Alice interpolates the scalar on an ordinary edge and splits between the endpoints of $G_\ell$ on the side edge.
At $J$ the parties run the finite tree of \lem{lem:guard}.

Although a large integer may require a long side test, all side work at any visited edge finishes in finite depth.
An ordinary advance has conditional probability $1/4$, or $1/8$ at $B$.
Infinitely many advances therefore have probability zero.
The resulting protocol has uniformly bounded positions and finite branching, even when the chosen word is noncomputable.

\begin{figure}[htb]
\centering
\small
\setlength{\unitlength}{1pt}
\begin{picture}(420,119)
 \put(3,110){\makebox(0,0)[l]{\bfseries Start}}
 \put(112,110){\makebox(0,0)[l]{\bfseries Alice's split}}
 \put(243,110){\makebox(0,0)[l]{\bfseries After Bob's split}}
 \put(412,110){\makebox(0,0)[r]{\bfseries Mass}}
 \linethickness{0.45pt}
 \put(3,100){\line(1,0){411}}
 \put(3,55){\makebox(0,0)[l]{$P_h(z,0)$}}
 \put(53,55){\line(1,0){19}}
 \put(72,16){\line(0,1){75}}
 \put(72,91){\vector(1,0){32}}
 \put(72,55){\vector(1,0){32}}
 \put(72,16){\vector(1,0){32}}
 \put(112,91){\makebox(0,0)[l]{$Q_{h f_B}$}}
 \put(112,55){\makebox(0,0)[l]{$P_{f_B}(z',t)$}}
 \put(112,16){\makebox(0,0)[l]{$D(t)$}}
 \put(167,91){\makebox(0,0)[l]{$1/2$}}
 \put(167,55){\makebox(0,0)[l]{$1/4$}}
 \put(167,16){\makebox(0,0)[l]{$1/4$}}
 \put(193,91){\line(1,0){42}}
 \put(193,55){\line(1,0){19}}
 \put(212,46){\line(0,1){18}}
 \put(212,64){\vector(1,0){23}}
 \put(212,46){\vector(1,0){23}}
 \put(193,16){\line(1,0){19}}
 \put(212,7){\line(0,1){18}}
 \put(212,25){\vector(1,0){23}}
 \put(212,7){\vector(1,0){23}}
 \put(243,91){\makebox(0,0)[l]{List at $B$ (Alice only)}}
 \put(243,64){\makebox(0,0)[l]{Test $f_B$}}
 \put(243,46){\makebox(0,0)[l]{Advance toward $U$}}
 \put(243,25){\makebox(0,0)[l]{Test $\ell$}}
 \put(412,91){\makebox(0,0)[r]{$1/2$}}
 \put(412,64){\makebox(0,0)[r]{$1/8$}}
 \put(412,46){\makebox(0,0)[r]{$1/8$}}
 \put(412,25){\makebox(0,0)[r]{$1/8$}}
 \put(243,7){\makebox(0,0)[l]{\bfseries Enter the sink $J$}}
 \put(412,7){\makebox(0,0)[r]{$\boldsymbol{1/8}$}}
\end{picture}
\caption{Beginning a number. For example, the choice $3$ uses $t=1/40$.
Three waits double the live scalar to $1/5$. The sink receives the same initial $t$ on a separate branch. The converse recovers these masses at a cut even when the protocol uses different splits.}
\label{fig:choice}
\end{figure}

\section{Extracting a branch from an arbitrary process}\label{sec:converse}

An arbitrary implementation need not make any of the splits in the figure.
We can nevertheless recover the indicated weights and counter values. We cut the process when Bob's coordinate at the current vertex first becomes nonpositive, using the limit if it stays positive.
At a finite crossing Alice's position can be random. We first show that her conditional mean still admits a continuation.

We call a position \emph{attainable} if a bounded process satisfying the one-actor equations \eq{eq:mart} starts there and has limit in $\T$ almost surely.
Let $\mathcal C_i$ denote the section of attainable Alice positions at Bob's $(e_i,0)$.
An initial Alice split makes this section convex.
At any finite stopping time, almost every recorded history has an admissible conditional continuation.
Indeed, disintegration on each event where the time equals a given integer preserves the countably many future cylinder identities of \lem{lem:law} and the almost sure limit condition simultaneously outside a null set.
This argument uses only the law of the numerical histories, so it applies to signed coordinates as well.
We need the mean to lie in the attainable section itself, even if the section is not closed.

\begin{lemma}[Averages of actual continuations]\label{lem:bary}
The mean of a bounded random vector in finite dimension is a finite convex combination of values from any specified full-measure set of realizations.
Consequently the mean of attainable Alice positions at a fixed Bob position is attainable. A common finite bound on the remaining number of Bob splits is preserved.
\end{lemma}

\begin{proof}
The mean lies in the closed convex hull of the values on the specified full-measure set.
If it lies on the relative boundary, a proper supporting hyperplane contains the random vector almost surely, since the nonnegative affine slack has mean zero.
Restriction to this hyperplane reduces the affine dimension.
If the mean lies in the relative interior, we can surround it by a small simplex inside the closed hull.
Approximating those vertices by points of the ordinary convex hull preserves enclosure. The zero-dimensional case is immediate.

Alice can realize the resulting finite convex combination by splitting first and then running the indicated continuations.
This adds no Bob split, and the maximum of the finitely many bounds suffices.
\end{proof}

\subsection{The vertex cut}

The incidence structure of the graph now constrains the order in which Bob can visit vertices.
At every terminal, and hence by conditioning at every finite time, we have
\begin{equation}\label{eq:inc}
 X_h\otimes\beta_k=0\quad(k\text{ not incident to }h),\qquad
 X_h\otimes b=0\quad(h\ne\ell).
\end{equation}
At least one block has nonzero mass.
Consequently two nonzero vertex coordinates confine Alice to the unique joining edge, with mass one, and three nonzero vertex coordinates are impossible.
We first show how the orientation of the edge restricts Bob's position on its line.

\begin{lemma}[Orientation]\label{lem:line}
On an edge $f=(i,j)$ an attainable position cannot have
$\beta=r e_i+(1-r)e_j$ with $r<0$.
\end{lemma}
\begin{proof}
We sample at the first exit from $\{\beta_i<0,\ \beta_j>1\}$, or at infinity if there is no exit.
Inside this region, \eq{eq:inc} confines Alice to $f$. A Bob move preserves her block, so $\beta$ remains on the line up to and including the exit move.
Alice alone cannot cause exit. Thus every finite exit has $\beta_i\ge0$.
On paths with no exit the limit stays in the closed region. Its interior contains no terminal because the reverse edge is absent. Hence $\beta_i=0$ at such a limit.
Both possibilities contradict the optional sampling identity $\E\beta_i(\tau)=r<0$.
\end{proof}
A crossing towards a neighbor must be balanced by a test on the same edge. The balance holds for Alice's entire position as well as for the probability of crossing.

\begin{lemma}[Exit balance]\label{lem:exit}
From $\beta=e_i$ take $\tau=\inf\{n:\beta_i(n)\le0\}$, using the limit if this is infinite.
There are no incoming crossings up to null events.
For each outgoing $f=(i,j)$ let $E_f$ denote $\{\tau=\infty,\ \beta_\infty=2e_i-e_j\}$ and $D_f$ denote $\{\beta_\tau=e_j\}$, including a limiting crossing when $\tau=\infty$. Then
\begin{equation}\label{eq:exit}
 \Pw(E_f)=\Pw(D_f)=W_f,\qquad
 \E[\one_{E_f}X_\tau]=\E[\one_{D_f}X_\tau] .
\end{equation}
When $W_f>0$, the common conditional Alice mean $g_f$ belongs to $G_f$.
If $f$ is ordinary then its crossings are finite and $g_f\in\mathcal C_j$.
From $\beta=e_J$ the process ends at a sink terminal almost surely, for any initial $b$.
\end{lemma}

\begin{proof}
Before crossing, Alice is supported on tags incident to $i$.
A finite crossing is made by Bob and preserves this support.
Since some $\beta_j$ with $j\ne i$ is nonzero, Alice is confined to the joining edge.
For an outgoing edge \lem{lem:line} forces $\beta_i=0$ and $\beta_j=1$.
For an incoming edge we have $\beta_j\ge1$.
If there is no finite crossing, the incident support persists in the limit.
A positive limiting $\beta_i$ gives a vertex terminal at $i$ or an outgoing test.
A zero limiting $\beta_i$ gives the same joining-edge classification as a finite crossing.

For a fixed neighbor $j$ we obtain the following possibilities. Events involving other neighbors contribute zero.
\[
\begin{array}{lc}
\toprule
\text{event at the cut}&\beta_j(\tau)\\
\midrule
\text{vertex terminal at }i &0\\
\text{test on }i\to j\text{ before crossing}&-1\\
\text{crossing on }i\to j&1\\
\text{crossing on }j\to i&\ge1\\
\bottomrule
\end{array}
\]
Since the graph has no opposed edges, an incoming neighbor can never supply the negative term.
Its coordinate has mean zero, excluding all incoming crossings. At the sink this leaves only sink terminals.
For an outgoing neighbor, optional sampling of $\beta_j$ and $X\beta_j$ proves \eq{eq:exit}.
Convexity puts the conditional mean on the test event in $G_f$.

At an ordinary crossing $b=0$ by \eq{eq:inc}.
A crossing at infinity would leave Alice with just one block and Bob at $(e_j,0)$, impossible for any list point in \eq{eq:lists}.
Thus these crossings occur at finite times. Almost every crossing history admits its full conditional future as a continuation.
Averaging those continuations by \lem{lem:bary} gives $g_f\in\mathcal C_j$.
The test event can depend on the limit, but it enters only through an integral identity.
\end{proof}

This extends the finite exit argument of \cite[Lemmas~7--9]{DFRfinite}.
In particular, the starting Alice vector at an ordinary vertex is a sum of weighted list points and the terms $2W_f g_f$, with the list weights and the $2W_f$ summing to one.
In a finite tree with at most $d_0$ remaining Bob splits, each ordinary crossing uses one or more of them.
The averaged successor can therefore be realized with at most $d_0-1$ Bob splits, including the initial Alice mixture of \lem{lem:bary}.

\subsection{Why the conditional means represent counters}

Suppose Alice starts at $P_h(z_*,w_*)$ with true counter pairs and incoming tag $h$ at vertex $i$.
Every incoming tag other than $h$ has zero mass. Only list points using that tag could contribute to its mass, and their contributions would be positive.
Such points therefore have zero weight. The mass on $h$ forces total list weight $1/2$, already ruling out a dead vertex.

For $i\ne B$ let $p_f$ be twice the list weight for edge $f$. Then $\sum_f p_f=1$.
The outgoing mass equation is $-p_f/2+2W_f=0$.
For $p_f>0$ the mean list data on that edge still lie in its box. Denoting means by bars and comparing all entries of the incoming and outgoing blocks gives
\begin{equation}\label{eq:cancel}
 (z_*,w_*)=\sum_f p_f(\bar z_f,\bar w_f),\qquad
 g_f=P_f(\bar z'_f,\bar w'_f)\in G_f\cap\mathcal C_j .
\end{equation}
Here primes apply the affine update to the means.
At $B$ the mass equation is $-1/4+2W_f=0$ on \emph{each} of $f_B,\ell$, giving
\begin{equation}\label{eq:sideweight}
 W_{f_B}=W_\ell=1/8,\qquad
 g_{f_B}=P_{f_B}(\bar z',\bar t),\qquad g_\ell=D(\bar t).
\end{equation}
Here the incoming average has a single ordinary edge of weight one and $w_*=0$.

Averaging respects the affine updates, but a priori it might mix different counter values. The second coordinate of each pair rules this out.

For a fixed counter let $(v_f,u_f)$ denote its mean pair \emph{before} the update on $f$, and $(v_*,v_*^2)$ for the starting pair.
In the outgoing mean the $y$ entry is exactly one.
The corresponding matrix in \eq{eq:psd} thus has determinant $d_f^2(u_f-v_f^2)\ge0$.
As in \cite[Lemma~10]{DFRfinite}, the incoming equations give
\begin{equation}\label{eq:variance}
 0=\sum_f p_f\big[(u_f-v_f^2)+(v_f-v_*)^2\big].
\end{equation}
Both terms are nonnegative, so each vanishes on every edge of positive weight.
The edge mean must therefore be the true pair, even when the individual list vertices used for interpolation lie off the counter curve.
The restrictions for true zero and positive counters are disjoint, forcing the correct branch at every deterministic test.

\subsection{The compulsory side crossing}

The variance identity determines the counters. It leaves open whether the scalar that controls waiting can start at zero.
This is where we need a test that permits some paths to remain at the origin.

\begin{lemma}\label{lem:positive}
At every attainable true start of a number, $\bar t>0$ in \eq{eq:sideweight}.
\end{lemma}
\begin{proof}
Suppose $\bar t=0$.
Nonnegativity forces the scalar parameter to vanish at every list point of positive weight.
The same argument for the side test shows that its outcome is $D(0)$ almost surely whenever it occurs.
Ordinary tests and ordinary crossings have zero cycle coordinates by confinement and \eq{eq:inc}.
At the side crossing we know only that the marker has \emph{mean} zero. This leaves both the individual positions and Bob's odd coordinates undetermined.

To preserve the martingale equations we stop only at finite ordinary crossings. More precisely, our stopping time is
\begin{equation}\label{eq:sigma}
 \sigma=
 \begin{cases}
 \tau,&\tau<\infty\ \text{and the crossing is ordinary},\\
 \infty,&\text{otherwise}.
 \end{cases}
\end{equation}
The type of crossing is known at a finite crossing, so $\{\sigma\le n\}\in\F_n$.
Stopping the original process at $\sigma$ leaves its filtration in place.
Every finite side crossing retains its entire continuation, which ends at $J$ almost surely by \lem{lem:exit}. An infinite side crossing is already a sink terminal.
The projection onto $(m,x)$ is thus a bounded one-actor martingale starting at $o$ and ending in $T$ with probability $1/8$ and at $o$ with probability $7/8$.
This contradicts \lem{lem:guard}.
The argument uses the individual crossing positions throughout and conditions only on the recorded past.
\end{proof}

\begin{proposition}[Extraction]\label{prop:extract}
The graph start is attainable exactly when the input tree has a branch. No instance has a finite-depth realization of the graph start.
\end{proposition}
\begin{proof}
A branch gives the protocol of \sect{sec:forward}.
For the converse, the ordinary mean successor at $B$ reaches $U$ through relays with $w>0$.
Whenever the end successor has positive weight, we follow it.
Otherwise the wait has weight one, so \eq{eq:cancel} doubles $w$ exactly and increments the counter.
Since the scalar stays in $[0,1]$, only finitely many such doublings are possible.
An end therefore occurs after finitely many waits and resets $w$ to zero.
The deterministic check then terminates, and rejection would give an empty attainable section.
Iterating produces a branch through the source tree.
We have selected successive attainable means. This requires neither an effective selector nor a positive probability of following the entire sequence.

In a finite tree each true configuration would still have an ordinary successor, now with a strictly smaller bound on the remaining number of Bob splits.
There is no accepting terminal, and rejection is impossible. The bound cannot decrease indefinitely.
\end{proof}

\section{One rational channel for all possible branches}\label{sec:channel}

So far a branch determines a protocol, and different branches can give different probabilities to the terminal labels.
A reduction to channel membership must specify every output block before we know whether a branch exists.
Following \cite[Lemmas~13--16]{DFRfinite}, we reserve a small fraction of the probability for the graph process. Local splits supply the balance of each prescribed block.
Two extra reference coordinates force any implementation to visit the graph start.
For convergent readouts we must show that each coordinate reaches zero at a finite time on a common set of positive probability.

\subsection{Reference coordinates and output supports}

We call the two signed affine spaces of \sect{sec:program} the payload spaces. Their dimensions are $p-1,q-1$.
We place them in rational coordinates using simplices centered at $a_0,b_0$ with corners $c_l,d_k$ and barycentric coordinates $\gamma^A,\gamma^B$.
For Alice we omit one mass and index the remaining coordinates by $i<p$. The coordinates are
\[
 \gamma_i^A(a)=\frac1p+\frac{a_i-a_{0i}}{2p^2(2n+10)},\qquad
 \gamma_p^A=1-\sum_{i<p}\gamma_i^A ,
\]
with the analogous expression in $q$ for Bob.
All displacements on the lists, edge sets, forward configurations and the construction of \lem{lem:guard} are bounded by $2n+10$.
For the matrices this follows from the trace cap in \eq{eq:psd}.
Even in the completed coordinate the loss is at most $(p-1)/(2p^2)$.
Thus all these points have coordinates at least $1/(2p)$ or $1/(2q)$ as appropriate.

We give each simplex an extra vertex, the apex $\star$, to distinguish the graph process from the rest of the protocol.
We write $[u,a]=u\star+(1-u)a$ with full barycentric vector $\Gamma=(u,(1-u)\gamma(a))$ and identify $a$ with $[0,a]$.
The respective apex masses are $\alpha$ for Alice and $\zeta$ for Bob.
From now on $X$ and $(\beta,b)$ denote the remaining coordinates scaled by $1-\alpha$ and $1-\zeta$, respectively.
Their mass sums are $1-\alpha$ and $1-\zeta$. This convention avoids division at the apex.

We index the graph labels by $j=1,\ldots,M_0$, counting each endpoint set of \eq{eq:psd} as one label. The parameters are
\begin{equation}\label{eq:params}
 r=2n+1,\qquad \tau_0=\frac{1}{16M_0pq},\qquad
 \lambda=\frac{\tau_0}{2r},\qquad \rho=\frac{\lambda}{4}.
\end{equation}
The full roots are $r_A=[1/2,a_0]$ and $r_B=[\lambda/2,b_0]$.
For input dimensions $D_A=p+1,D_B=q+1$ we encode a full position $a$ as a diagonal reference by
\begin{equation}\label{eq:encode}
 \mathcal E_i(a)_{jj}=\frac1{D_i}+
 \frac{\Gamma_j(a)-\Gamma_j(r_i)}{2D_i},\qquad i=A,B .
\end{equation}
The entries are at least $1/(2D_i)$ on the full simplex and the roots are maximally mixed.
Conversely, the diagonal of any reference determines a position by inversion of \eq{eq:encode}.
The inverse is affine, so the signed positions are uniformly bounded for the fixed instance even if intermediate points leave the simplices.

A label can specify either a point or a whole set of matrices. We encode this distinction in the support of the corresponding output block.

\begin{lemma}[Rational supports]\label{lem:support}
Each label has a real rational product density $\Theta_j$ on the two local reference--output systems.
Its Bob factor is pure and its Alice factor is a normalized projection of rank at most $r$.
The reference positions of product densities supported on this block are exactly the pairs allowed by the label.
\end{lemma}
\begin{proof}
For a rational point of a full simplex we purify \eq{eq:encode} using four orthogonal output coordinates per reference index, disjoint for distinct indices.
Indeed a nonnegative rational $a/b$ is a sum of four rational squares. We can express $ab$ as a sum of four integer squares and divide the integers by $b$.
Let $\psi_i(a)$ denote the pure density, with $a$ now denoting the position.
Similarly, any real rational positive semidefinite matrix of order $r$ has a rational factorization $L^{\mathsf T}L$ with $4r$ rows.
Successive Schur complements at positive diagonal pivots leave a zero residual once no such pivot remains, by positivity.
The rank-one terms have nonnegative rational coefficients to which the same four-square construction applies.
Finite search makes these choices computable.

For an Alice label in \eq{eq:psd} with $w_f$ fixed, let $\sigma$ be a density on an index zero and $n$ pairs of indices.
On the principal pairs we set $N_l=2n\,\operatorname{Re}\sigma[l]$.
This parametrizes the entire label. Each real part is positive semidefinite on real vectors, and conversely diagonal blocks $N_l/(2n)$ with the trace slack at index zero realize any admissible tuple.
Let $g(\sigma)$ denote the resulting position.
Each diagonal entry of $\mathcal E_A(g(\sigma))$ is of the form $\Tr(E_j\sigma)$, since $\Tr\sigma=1$ lets us homogenize constants.
Explicitly, for $h(\sigma)=\mathcal E_A(g(\sigma))_{jj}$ and $h_s=h([e_s])$ we have
\[
 (E_j)_{ss}=h_s,\qquad
 (E_j)_{st}=(E_j)_{ts}
   =h\big([e_s+e_t]/2\big)-(h_s+h_t)/2\quad(s<t).
\]
Here $[v]=vv^*$ and $e_s$ is a coordinate vector. Only the real part of $\sigma$ enters $h$, so these entries give the formula also for complex densities. The effects are rational, positive by testing all pure states, and sum to $I$.

For $L_j^{\mathsf T}L_j=E_j$ we define
\[
 Wv=\sum_j |j\rangle_{\rm ref}|j\rangle_{\rm out}\otimes L_jv .
\]
Then $W^*W=I$. Every density on its range has the form $W\sigma W^*$.
Tracing out the output copy of $j$ removes the reference off-diagonals, leaving exactly $\mathcal E_A(g(\sigma))$.
The prescribed Alice factor is $WW^*/r$ on a range label. All remaining factors are pure point states.
Before flags the local output dimensions $4rD_A,4D_B$ suffice.
\end{proof}

\subsection{The fixed blocks}

It remains to assign weights to the blocks so that the joint reference is maximally mixed and there is room for any successful graph process.
For each $\Theta_j$ let $L^j$ be the outer product of its payload barycentric vectors, with $\sigma=I/r$ for a range label.
For $1\le l\le p$ and $1\le k\le q$ the four arrays are
\begin{equation}\label{eq:arrays}
 R_{lk}=\frac1{pq},\qquad
 B_{lk}=\tau_0\sum_j L^j_{lk}-\rho R_{lk},\qquad
 U_k=\sum_l B_{lk},\qquad S_{lk}=(1-\lambda)R_{lk}-2B_{lk}.
\end{equation}
Here $B_{lk}$ is an array, distinct from the vertex $B$.
Let $\Psi(a,b)=\psi_A(a)\otimes\psi_B(b)$.
Both laboratories receive the same output flag in orthogonal local registers.
We prescribe the normalized Choi matrix by its diagonal blocks on the matched flags.
\begin{equation}\label{eq:flags}
\begin{array}{cl}
\toprule
\text{flag}&\text{unnormalized block}\\
\midrule
 M&(\lambda/2)\Psi(\star_A,[1/2,b_0])\\
 V&\rho\,\Psi(a_0,\star_B)\\
 H_j&\tau_0\Theta_j\\
 U(k)&U_k\Psi(\star_A,d_k)\\
 S(l,k)&S_{lk}\Psi([1/2,c_l],d_k)\\
\bottomrule
\end{array}
\end{equation}

\begin{proposition}\label{prop:channel}
Formula~\eq{eq:flags} specifies a real rational separable channel computably from the tree index, in dimensions independent of the index.
\end{proposition}
\begin{proof}
Each $L^j_{lk}\ge1/(4pq)$, so $B_{lk}\ge(\tau_0 M_0/4-\rho)/(pq)>0$ and $2B_{lk}\le 2\tau_0 M_0=1/(8pq)$.
This gives strictly positive weights throughout.
Indexing the apices by 0, we find that the sum of the weighted full barycentric tensors has entries
\[
\begin{array}{cll}
(0,0)&\lambda/4&\\
(l,0)&\rho/p&=\lambda/(4p)\\
(0,k)&\lambda/(4q)+U_k+\tfrac12\sum_l S_{lk}&=(2-\lambda)/(4q)\\
(l,k)&\tau_0\sum_j L^j_{lk}+\tfrac12 S_{lk}&=(1-\lambda/2)/(2pq).
\end{array}
\]
These equal the entries of $\Gamma(r_A)\otimes\Gamma(r_B)$.
The affine maps \eq{eq:encode} act linearly on homogeneous barycentric vectors, so the joint reference is maximally mixed.
On flag $H_j$ the entry with local row and column indices $(s,t)$ and $(u,v)$ is $\tau_0(\Theta_j^A)_{st}(\Theta_j^B)_{uv}$. For a range label Alice's entry is $r^{-1}\sum_{\nu=1}^r W_{s\nu}W_{t\nu}$, and a point factor has entries given by products of two purification coordinates. The other rows of \eq{eq:flags} use the same entry rule with their stated weights. All cross-flag entries and entries outside matched blocks are zero. This gives a separable Choi matrix over $\Q$.

To check uniformity we encode the input string as the binary integer $e$ obtained by prefixing a one.
The interpreter starts with $e$ in one counter and zeros elsewhere and decodes its input by the tape simulation of \sect{sec:program}.
We represent rationals by reduced signed binary numerators and positive binary denominators.
If $C_0$ is the largest initial counter, the pair $(2^{-c},4^{-c})$ requires at most $2C_0+1$ bits per denominator.
Each rational before the four-square step has bit length $O(1+C_0)$, since the dimensions, number of labels and number of field operations, including Schur complements, are fixed.
For $a/b\ge0$ a search of the integer box $[0,\lfloor\sqrt{ab}\rfloor]^4$ in a fixed order yields the factor.
The same bit bound holds for its entries, all remaining sums and products, and the fixed padding below.

Thus even the dense output has $O(1+e)$ bits with constants depending on the interpreter.
Exhaustive four-square search gives a crude $2^{O(1+e)}$ bit-operation bound.
Here $e$ is the \emph{value} of the encoded string and can be exponential in its length.
Computing the channel requires no tree traversal, branch or protocol limit.
\end{proof}

\subsection{Completing any successful graph protocol}\label{sec:residual}

Bob splits $r_B$ to $[1/2,b_0]$ with probability $\lambda$ and to $b_0$ otherwise.
In the first case Alice splits equally to $\star_A$ and $a_0$. The apex gives flag $M$.
At $a_0$, Bob splits equally to $\star_B$ and $b_0$, giving flag $V$ and the graph start, respectively.
Thus the graph receives weight $\rho$.

On this branch the parties run the protocol of \sect{sec:forward} with the supported extensions of \lem{lem:support}.
Before we multiply by $\rho$, the protocol contributes a matrix $Z_j$ to each label $j$.
The traces sum to one. At each label Bob's factor is a fixed pure density. The Alice factor of $Z_j$ is supported on the prescribed range and has trace at most one.
Therefore $0\preceq Z_j\preceq r\Theta_j$ and
\[
 Y_j=\tau_0\Theta_j-\rho Z_j,\qquad
 y_j=\Tr Y_j\ge\tau_0-\rho r=7\tau_0/8 .
\]
Each $Y_j$ is a positive product because the Bob factor is common.
Let $a_j,b_j$ denote the payload positions of $Y_j/y_j$ and let $s_0=\sum_j y_j=\tau_0 M_0-\rho$.
Since the graph starts at the two simplex centers, preservation of cross-party barycentric products gives the graph tensor $R$.
Linearity for the fixed Bob factor now yields
\begin{equation}\label{eq:residual}
 \sum_j y_j\gamma^A(a_j)\otimes\gamma^B(b_j)=B .
\end{equation}
The residuals depend on the branch. Their joint barycentric tensor, like the target blocks in \eq{eq:flags}, is fixed in advance.

The other initial branch, of mass $1-\lambda$, must supply these residuals. The parties first draw $j$ with probability $y_j/s_0$.
Alice proposes $[1/2,a_j]$ with probability $1/p$. Otherwise she retains her half-apex with payload $(p a_0-a_j)/(p-1)$.
Independently, Bob proposes $b_j$ with probability $1/q$ and uses $(q b_0-b_j)/(q-1)$ otherwise.
The fallback barycentric entries $(1-\gamma^A_l(a_j))/(p-1)$ and $(1-\gamma^B_k(b_j))/(q-1)$ are nonnegative.
If both proposals succeed, the parties accept them with probability
\[
 \frac{2s_0pq}{1-\lambda}\le\frac{1}{8(1-\lambda)}<1 .
\]

The unconditional accepted mass for $j$ is $2y_j$.
Alice splits equally between payload and apex. The payload supplies $Y_j/y_j$ at flag $H_j$ with mass $y_j$.
At the apex Bob splits to corners, giving the column sums $U_k$ of \eq{eq:residual}.
On all remaining outcomes the parties split their current payloads independently to corners, retaining Alice's half-apex.
The payload tensor before acceptance was $(1-\lambda)R$.
Acceptance removes $2B$ by \eq{eq:residual}, leaving precisely the $S(l,k)$ weights.
This proves almost sure implementation of \eq{eq:flags} on positive instances.

\subsection{How the flags force two finite hits}\label{sec:hits}

For an arbitrary implementation we know only that the mean readouts converge. We first show how the flags constrain individual limiting reference pairs. The two apex coordinates will then locate the graph start in the finite public history.

\begin{lemma}[Limiting labels]\label{lem:limits}
If one tree has readouts converging to \eq{eq:flags}, its limiting reference positions almost surely belong to the permitted union of pairs.
The event $V$ of a limiting pair of type $V$ has probability exactly $\rho$.
\end{lemma}

\begin{proof}
Let $P$ project onto the direct sum of the matched flag supports in \eq{eq:flags}.
A product density supported on $P$ has independent flag distributions with zero probability of disagreement.
Both are therefore concentrated on the same singleton.
Positivity eliminates coherences with unused flag spaces. The remaining support condition gives precisely the allowed reference pairs by \lem{lem:support}.

At the common readout depths the expectation of the leakage $\Tr((I-P)\bigotimes_i U_n^i)$ tends to zero.
Along a deterministic subsequence the expected leakages are summable. Almost surely the leakage then tends to zero, while the references converge along the entire process.
Compactness of local densities shows that every cluster point of the product readouts on this subsequence is supported on $P$ and has the limiting references.
Only $V$ has apex coordinates $(0,1)$.
Thus the conditional probability of Alice's $V$ flag converges along the subsequence to the indicator of type $V$, even if the readouts oscillate.
Its expectations tend to $\rho$, proving the assertion.
\end{proof}

\begin{lemma}[Two finite hits]\label{lem:hits}
A convergent implementation of \eq{eq:flags} has a positive-probability set of finite histories at the graph start with full conditional continuations ending in $\T$ almost surely.
For a finite implementation these continuations have bounded depth.
\end{lemma}
\begin{proof}
Let $H$ denote the union of the graph types $H_j$.
The possible terminal apex pairs in the order of \eq{eq:flags} are
$(1,1/2),(0,1),(0,0),(1,0),(1/2,0)$.
Consequently at the limit, and by separate affinity and conditioning at every time,
\begin{equation}\label{eq:apex}
 \alpha,\zeta\ge0,\qquad
 \alpha(\zeta-1/2)\le0,\qquad
 \zeta\big(X-(1-\alpha)a_0\big)=0 .
\end{equation}

Let $S_0$ be the first hit of $\alpha=0$.
On $V$ eventually $\zeta>1/2$, so $S_0<\infty$.
At a finite hit Alice has moved, and the preceding positive $\alpha$ gives $\zeta_{S_0}\le1/2$.
Thereafter $\alpha$ is absorbed at zero and only $V,H$ remain.
On $\{S_0<\infty\}$ we have $\Pw(V\mid\F_{S_0})=\zeta_{S_0}$.
For $E_0=\{S_0<\infty,\ \zeta_{S_0}>0\}$ this yields
\begin{equation}\label{eq:positivehits}
 \E[\one_{E_0}\zeta_{S_0}]=\rho,\qquad
 \Pw(E_0\cap H)=\E[\one_{E_0}(1-\zeta_{S_0})]\ge\rho .
\end{equation}

On $E_0$ let $U_0$ be the first subsequent hit of $\zeta=0$.
Until then $X=a_0$ by \eq{eq:apex}.
No graph terminal has this Alice position. Indeed only list points at $s$ use $h_0$, and those have other nonzero blocks.
Thus $U_0$ is finite on $E_0\cap H$.
Bob causes the hit and leaves $X=a_0$ unchanged.
After $S_0$ the mixed products $\mu_{h_0}\beta_k$ for $k\ne s$ and $\mu_{h_0} b$ vanish at both possible terminal types $V,H$, hence at all intervening times.
At $U_0$ the tag mass is one, so $(\beta,b)=(e_s,0)$.
Both apex coordinates stay zero thereafter.

By \eq{eq:positivehits} the second hit occurs at a finite time on a positive-probability subset of $E_0$.
Almost every such history gives the desired continuation.
The event $H$ served to bound the probability of reaching the second hit. We condition the continuation only on the history recorded there.
\end{proof}

\subsection{Following a finite word in the original law}\label{sec:word}

For existence it was enough to pass from one attainable mean to the next. To bound depths and stopping costs we need the probabilities of finite words in the \emph{original} law.

We mark the event of reaching the second hit of \lem{lem:hits} on $E_0$.
For a finite string of ordinary edges we extend this event one edge at a time, restarting the vertex cut at the preceding hit and requiring a finite crossing on the indicated edge.
Each event is measurable at its last hit and imposes no restriction on the future.

At a marked event of positive probability with true conditional mean, Bob is at the current vertex but Alice's position can be random.
Starting from her mean, Alice can reveal the random history and position in a single split. The parties can then continue according to the full conditional law.
This leaves the vertex cut unchanged. Thus \eq{eq:cancel}--\eq{eq:variance} apply to the marked events themselves.
Each extension of positive mass has the true updated counter pairs in mean.
Its relative mass is $p_f/4$ away from $B$, and $1/8$ for the ordinary edge at $B$.
If no end has positive mass, the wait doubles the scalar mean.

Every positive end crossing extends to a branch.
After the reset the deterministic check cannot reject at an attainable configuration, and we have a fresh choice at $B$.
The doubling argument also extends a positive wait crossing whose updated scalar mean is positive.
A wait of positive mass can, however, have mean zero. We have no such guarantee for that wait.

To recognize a crossing one might try to test when the old vertex coordinate becomes zero.
Equality to zero is not decidable for computable reals in general. We can instead wait until Alice acquires a new tag.

\begin{lemma}[Recognizing crossings]\label{lem:open}
For a process from the graph start with limit in $\T$, the marked event for each finite ordinary edge word agrees almost surely with an effectively enumerable union of open cylinder sets. The cylinders use strict rational polynomial inequalities in finite histories.
\end{lemma}
\begin{proof}
Let the word be $i_0\to i_1\to\cdots\to i_r$. The empty word imposes no condition. For $r>0$ our certificates consist of integers
\[
 n_0=0,\qquad n_1>0,\qquad n_a\le m_a\ (1\le a\le r),\qquad m_a<n_{a+1}\ (1\le a<r).
\]
The certificate requires $\beta_{i_a}>0$ from $n_a$ through $n_{a+1}-1$ for $0\le a<r$ and $\beta_{i_r}>0$ from $n_r$ through $m_r$.
At time $m_a$, $1\le a\le r$, Alice must have a nonzero block on a tag not incident to $i_{a-1}$.
This is strict positivity of a sum of squares.

Suppose first that these tests pass. Starting at $i_{a-1}$ the first crossing cannot precede $n_a$, by the required positivity of the old coordinate. It must occur by $m_a$, since \eq{eq:inc} makes the old coordinate zero there. The new coordinate is positive throughout this window, so \lem{lem:exit} forces exactly the indicated edge. This proves the implication inductively, since the new coordinate stays positive until the next window begins.

Conversely, the actual crossing times can serve as $n_a$.
At arrival Alice is confined to the edge just crossed.
Before the next crossing she must acquire a block on another tag incident to $i_a$, since Bob makes the crossing and Alice must already be on the next edge.
If there is no further finite crossing, the limit is a list or outgoing test at $i_a$, or a limiting side crossing.
Each uses a tag other than the arrival edge.
In either case a nonzero such block occurs at a finite time while the new coordinate is positive, and no other tag joins the same two vertices.
This supplies $m_a$ even for the final edge.
The exceptional sets in the cut identities form a countable family of null sets.
\end{proof}

Thus we can certify a crossing at the later time $m_a$ even when we cannot compute the crossing time itself.

\subsection{The promise and the fixed signature}\label{sec:promise}

Why does even a tree with no branch give a channel that admits arbitrarily good finite approximations? The first check of a prefix can be delayed as long as necessary.

\begin{lemma}\label{lem:promise}
For every tree index the channel \eq{eq:flags} belongs to $C\setminus F$.
\end{lemma}
\begin{proof}
For each $k$ the parties can set $t=2^{-k}/5$ at their first visit to $B$.
They wait $k$ times and truncate on returning to $U$, before testing any word. They finish all side branches.
The one unfinished branch has weight at most $4^{-k}$ and admits an arbitrary product extension at its current references.

The vector of finished label contributions has a jointly convergent subsequence in a finite-dimensional compact set.
The limits $Z_j$ satisfy the support bounds and have traces summing to one.
They give graph tensor $R$, since all positions stay bounded and the missing mass tends to zero.
Pairing each finite prefix in the subsequence with the \emph{same} finite residual completion of \sect{sec:residual} for these limits gives channels converging to \eq{eq:flags}.
The initial choice of $t$ varies with the desired accuracy, as the closure problem allows.
A finite implementation would give a finite graph tree by \lem{lem:hits}, contrary to \prop{prop:extract}.
\end{proof}

To put all instances on one square signature, we fix $d$ large enough for every local input and flagged output above and in both deterministic specializations of \sect{sec:closure}, including any reserved live workspace.
We also allow room in $d$ for the example of \sect{sec:gap} and the fixed program of \sect{sec:moments}.
For a coordinate isometry $V$ the embedding $Z\mapsto VZV^*$ has a rational channel left inverse
\begin{equation}\label{eq:pad}
 Z\longmapsto V^* Z V+\Tr((I-VV^*)Z)|0\rangle\langle 0| .
\end{equation}
Local left inverses on the inputs and embeddings on the outputs give the padded channel. Interchanging these operations recovers the original channel.
These fixed operations preserve all the protocol classes used in \eq{eq:main}, including consistency across readouts, and preserve distance to $F$ by contractivity in both directions.
Changing the probe incurs at most a constant dimension factor in event probabilities. All pre- and postprocessing here is local.

\begin{proof}[Proof of \thm{thm:main}]
The reduction sends each index in the family of \sect{sec:program} to the channel with blocks \eq{eq:flags}, padded as above.
A branch supplies a finitely branching witness in $A$.
Conversely, a witness in $L$ gives an attainable start by \lem{lem:hits} and hence a branch by \prop{prop:extract}.
Every image satisfies the promise by \lem{lem:promise}, and \lem{lem:law} supplies the analytic upper bounds.
\end{proof}

\section{Depth beyond hyperarithmetic schedules}\label{sec:rate}

The approximations in the preceding proof delay the first choice longer and longer. They illustrate the quantifier order behind \thm{thm:rate}.
For $\Phi\in C$, the independent approximation bound in \prop{prop:modulus} gives a computable $R(j)$, uniform at fixed input dimensions, such that
\[
 \forall j\ge1\quad\exists\,\Psi_j\in F_{R(j)}
 \qquad \|\Psi_j-\Phi\|_\diamond\le 2^{-j}.
\]
This follows by setting $\eta=2^{-j}/D$ in \eq{eq:modulus}.
For rational input, real quantifier elimination even selects a finite tree with real algebraic parameters for each accuracy. Its first split may depend on $j$.

A schedule on one protocol imposes a different requirement.
We must fix a process $\mathcal P$ and a deterministic sequence $(d_j)$ that work simultaneously for all $j$.
The desired accuracy determines when to read. No accuracy parameter is supplied to the parties as they choose their next split.
Only the bound $r$ must be hyperarithmetic. The readout depths need not be computable from $r$.

To separate this effectiveness requirement from the choice of local operations, we first prescribe finitely many deadlines.
For a channel code $x$ and a list $r(1),\ldots,r(m)$, let $Q(x,r{\upharpoonright}m)$ ask for one finite tree with
\[
 d_1<\cdots<d_m,\qquad d_j\le r(j),\qquad
 \|J_{d_j}-J_x\|_1\le 2^{-j}\quad(1\le j\le m).
\]
The depths refer to alternative readouts on the same prefix operations.

\begin{lemma}[Fixed deadlines]\label{lem:deadlines}
The finite predicate $Q$ is decidable.
For any total function $r$, all its finite tests pass if and only if a single process and a single increasing depth sequence meet all the deadlines and error bounds.
\end{lemma}

\begin{proof}
There are finitely many candidate depth lists, each fixing one readout level per accuracy across all seeds and histories.
For a given list we compress as in \prop{prop:width}, preserving the child's active reference together with the vector of conditional output matrices for \emph{all} requested depths still ahead.
This vector has real dimension at most $m(DE)^2$.
The current readout can be fixed before compression because it acts on the present purification only on truncation.
Compression of the public seed likewise preserves the whole vector.
All constraints are semialgebraic, including the closed trace-norm comparisons expressed via the positive square root of $X^*X$.
This proves decidability. Truncating an infinite witness proves necessity.

Conversely, given witnesses for increasing $m$, we pass to a diagonal subsequence along which each $d_j$ eventually stabilizes, since it is bounded by the fixed $r(j)$.
Strict increase persists. The arity bounds may grow with $m$, so we pass to laws on a common space of histories.
We extend the finite processes by constant references, dummy actors and valid readouts at unused times.
Their laws on the compact product of \lem{lem:law} have a weakly convergent subsequence.
The closed support conditions and the cylinder equations \eq{eq:cyl} pass to the limit.
At each stabilized depth the mean product readout depends continuously on the law, and the norm bound is closed. Thus the limit satisfies every requirement.
It need not have countable support. No almost sure termination constraint is used in this compactness argument.
\end{proof}

\subsection{Which schedules are possible?}

On the reduction family, the information needed to bound readout depths is exactly the information needed to bound the entries of some branch.
Computing the branch itself can require more.
In the next lemma all computability statements are relative to an arbitrary oracle $z$, and the bounds may depend on the fixed instance.

\begin{samepage}\begin{lemma}\label{lem:bounded}
For the reduction in \thm{thm:main} the following are equivalent.
\begin{enumerate}
\item A single process meets the error and depth conditions in \eq{eq:quant} under some $z$-computable schedule for the given channel.
\item The source tree has a branch bounded coordinatewise by a $z$-computable function.
\item Some almost surely terminating realization has a $z$-computable tail bound, with residual probability at most $2^{-j}$ at the $j$th deadline.
\end{enumerate}
\end{lemma}\end{samepage}

\begin{proof}
For $(3)\Rightarrow(1)$ let $s$ be the tail bound.
At depths $d_j=j+\max_{1\le i\le j+1}s(i)$ the parties read the stopped outputs and use arbitrary extensions elsewhere.
The extra index absorbs the factor two in the truncation estimate of \sect{sec:model}.

For $(2)\Rightarrow(3)$ we run the forward construction on the bounded branch. If $b(i)$ bounds its $i$th entry, then by depth
\[
 C_1+C_2 N+2\max_{1\le i\le N} b(i)
\]
all exits through the first $N$ ordinary edges have finished. Indeed the side test for symbol $k$ takes at most $2k+O(1)$ steps and a path takes at most one such test. Every instruction of a long deterministic check is itself charged to an edge. The residual completion has fixed finite depth. Only a mass of at most $4^{-N}$ can still be running. These arguments survive padding by \sect{sec:promise}, which costs a fixed factor in probabilities.

For $(1)\Rightarrow(2)$ we first remove the padding.
By \eq{eq:diamond} a constant shift in $j$ absorbs the fixed factor in trace error.
The schedule gives us no description of the protocol.
We will cover the space of possible laws by finitely many tests, each certifying one complete choice of a number.

Following \lem{lem:law}, we represent a law $\mu$ by its cylinder polynomial integrals, each bounded in absolute value by a computable integer. We also record the discrete choices of depths allowed by the schedule.
The local conditions, \eq{eq:cyl} and the scheduled norm bounds give a $z$-effective list of closed semialgebraic constraints, each involving finitely many coordinates.
For a support condition $g\ge0$ we impose $\int gp\ge0$ for all rational polynomials $p$ nonnegative on the relevant finite box.
Uniform approximation of nonnegative continuous functions by squares proves sufficiency. Both signs together express an equality.

We need a compact family of laws starting at the graph.
By \lem{lem:hits} some fixed time $h$ has positive probability of being the second hit on $E_0$ for one witness.
For that witness we fix such an $h$ and a rational $a>0$ below the probability. Both may enter the algorithm as constants.
We introduce a second probability law $\nu$ on the same history space with $a\nu\le\mu$, requiring the graph start at $h$ under $\nu$ and the split equations for $\nu$ from $h$ on.
Testing domination on nonnegative cylinder polynomials gives another compact system of the same kind.
Conditioning the original witness on the stated hit proves nonemptiness, since the event is known by time $h$.

For \emph{every} pair of laws in this system the limiting support conclusion of \lem{lem:limits} transfers by domination.
Both apex coordinates vanish from $h$ on under $\nu$, by nonnegativity and the martingale equations.
Thus the projected law starting at $h$ ends in $\T$ almost surely. We have avoided any need for an effective disintegration of $\mu$.

By \lem{lem:open}, positive $\nu$-probability of a word can be expressed as an enumerable union of strict tests
$\int p\,\dd\nu>b$ with rational cylinder polynomials $p$ and rational $b$.
Indeed, minima and positive parts of the defining polynomials give a continuous nonnegative function positive exactly on a given open cylinder.
Quantifier elimination finds uniform polynomial approximations of error at most $\epsilon$.
For thresholds $b>\epsilon$ even the corresponding \emph{closed} test $\int p\,\dd\nu\ge b$ still certifies positivity.

We build a tree whose root carries the compact system and the empty word.
Each node carries a compact subsystem and a word ending at $B$ that has positive probability for every pair of laws in that subsystem.
The strict tests for extensions by one complete number, including a successful return to $B$, cover this subsystem.
Indeed, following an end whenever possible, as in \sect{sec:word}, completes a number in finitely many crossings of positive probability. The check cannot reject.

We can find a finite subcover relative to $z$.
The negations of the strict tests are closed. By compactness, emptiness of their intersection with the subsystem is witnessed by a finite infeasible sublist, and real quantifier elimination decides finite infeasibility.
For each selected test we make a child labelled by its extension and adjoin the corresponding closed test to the subsystem.
The children still cover their parent. The search includes the empty candidate cover, so it terminates even for an empty subsystem without listed extensions.

We obtain a $z$-computable tree with explicit finite child lists.
A pair in the original nonempty system belongs to a nested chain of children whose words all complete successful tests.
The largest new symbol at each level therefore gives a coordinatewise bound on a branch, proving (2).
\end{proof}

\begin{proof}[Proof of \thm{thm:rate}]
Let $H(x)$ denote existence of a hyperarithmetic schedule on some process for the channel coded by $x$. By \lem{lem:deadlines},
\[
 H(x)\ \Longleftrightarrow\ \exists r\in\Hyp\ \forall m\ Q(x,r{\upharpoonright}m).
\]
The predicate $\forall m\,Q(x,r{\upharpoonright}m)$ is arithmetical relative to $r$.
By \lem{lem:deadlines} it already accounts for all choices of process and readout depths.
Kleene's hyperarithmetic quantification theorem \cite[Thm.~3H.1]{Moschovakis} therefore gives the $\coan$ upper bound.

For a recursive tree the existence of a hyperarithmetically bounded branch implies the existence of a hyperarithmetic branch.
Indeed, in the tree restricted by the bound, the jump of the bound decides whether an extension survives to every finite level.
Finite branching makes this sufficient to select successive entries of a branch, and one more jump preserves hyperarithmeticity.
Thus \lem{lem:bounded} identifies $H(\Phi_e)$ with existence of a hyperarithmetic branch.

The Spector--Gandy theorem \cite[Thm.~3H.2]{Moschovakis} expresses every lightface $\coan$ predicate on integers as existence of a hyperarithmetic branch in a uniformly recursive tree. The bounded simulation of \sect{sec:program} preserves the branches of these total tests. This proves $\coan$-hardness.

To enforce the promise we use a fixed recursive ill-founded tree with no hyperarithmetic branch \cite[Lemma~7.18]{Marker}.
Its existence also follows from the preceding argument.
Otherwise ill-foundedness in our universal family would be equivalent to existence of a hyperarithmetic branch, a $\coan$ predicate by Kleene's theorem, contradicting the diagonal argument in \sect{sec:program}.

We join each source tree and this fixed tree under distinct first symbols.
Adding or deleting one initial symbol preserves hyperarithmeticity. Thus the union preserves existence of a hyperarithmetic branch while ensuring that \emph{every} image lies in $A\setminus F$.
The fixed tree alone gives $\Phi_*$ in \eq{eq:quant}.
If any realization had finite mean depth, an integer exceeding that mean would give a computable tail bound by Markov's inequality.
Diamond error dominates normalized Choi trace error, and the reverse comparison costs only an index shift.
We give the independent approximation bound in \sect{sec:distance}.
\end{proof}

For the exceptional instance alone there is a shorter existence argument.
On the reduction family $H$ implies ill-foundedness.
If the converse held, the $\an$-complete source would be $\coan$ by the upper bound for $H$.
The branch argument tells us in addition which schedules are possible on each instance.

\section{Stopping costs and computable presentations}\label{sec:cost}

A readout deadline bounds the time needed to achieve a specified accuracy.
We now ask about the time at which an exact protocol actually finishes.
Let $T$ denote the number of public splits of an almost surely terminating protocol, measured on the normalized Choi probes.
By the event bound of \sect{sec:model}, expectations of nonnegative costs on arbitrary inputs increase by at most a factor $D$.
The probe convention therefore leaves existence of a finite uniform moment or a computable tail bound unchanged.

\begin{theorem}\label{thm:cost}
Each of the conditions $\E T<\infty$ and $\E b^T<\infty$ for some $b>1$ gives a $\Sigma^0_2$-complete exact membership problem.
Existence of a total computable $r$ satisfying
$\Pw(T>r(j))\le2^{-j}$ for all $j\ge1$ gives a $\Sigma^0_3$-complete problem.
Existence of a computably presented protocol as defined below is also $\Sigma^0_3$-complete.
All four lower bounds hold under the promise of \thm{thm:main}.
\end{theorem}

\subsection{One arity bound for all cost tests}

An increasing unbounded cost controls the probability that the protocol is still running. This lets us recover almost sure termination from finite tests, even though termination itself need not survive a limit of protocol laws.

\begin{lemma}\label{lem:cost}
Let $g\colon\N\to\Q_{\ge0}$ be computable, nondecreasing and unbounded, and let $K\ge1$ be an integer.
Existence of an exact realization with $\E g(T)\le K$ is equivalent to a universal sequence of decidable finite tests.
\end{lemma}
\begin{proof}
At horizon $n$ some leaves may have stopped by $n$ while all other paths remain live at $n$.
Let $S_m$ be the unnormalized sum of stopped outputs through depth $m$.
The finite test asks whether such a tree can satisfy
\[
 S_n\preceq J_\Phi,\qquad \E g(T\wedge n)\le K .
\]
Positivity of the remaining Choi contribution proves necessity.
We need no separate implementation of that remainder.
The data to preserve at a split are the active marginal, the conditional sum of stopped outputs and one conditional cost.
As in \prop{prop:width}, arity $2+d^2+(DE)^2$ suffices, also for the seed.
The finite table of rational costs makes the test semialgebraic.

Here the arity is uniform over all horizons, unlike the bound in \lem{lem:deadlines}.
We give zero-probability children valid default continuations and extend each witness beyond its horizon by dummy data.
Compactness then yields a subsequence converging on every finite prefix, with the discrete topology on stop bits and actors.
All local requirements are closed. For $m\le n$, each longer witness satisfies
\[
 0\preceq S_m\preceq S_n\preceq J_\Phi,\qquad
 \E g(T\wedge m)\le\E g(T\wedge n)\le K .
\]
These bounds pass to the limiting prefix at $m$.
For $g(m)>0$ the surviving mass is at most $K/g(m)$, which tends to zero.
The limit therefore stops almost surely. Its stopped sum equals the target since the positive residual has trace zero.
Monotone convergence gives the cost bound for that same realization.
\end{proof}

\begin{proof}[Completion of the proof of \prop{prop:arity}]
Any witness in $A$ admits increasing integers $r(j)$ with $\Pw(T>r(j))\le2^{-j}$.
The integer cost $g(t)=\#\{j:r(j)<t\}$ is unbounded and has expectation at most one.
In \lem{lem:cost} only decidability required a computable cost table. The compactness argument still applies and gives an almost surely terminating witness with the asserted arity.
\end{proof}

For $g(t)=t$ or $g(t)=b^t$ we quantify existentially over $K$ and, in the second case, a rational $b>1$.
Any admissible real base can be decreased to such a rational one.
The lemma gives the $\Sigma^0_2$ upper bounds with arbitrary real local parameters.

For a computable tail bound, we can enlarge the schedule to make it strictly increasing and define
\[
 g(t)=\#\{j\ge1:r(j)<t\}.
\]
The function is computable, nondecreasing and unbounded. By Tonelli's theorem,
\[
 \E g(T)=\sum_{j\ge1}\Pw(T>r(j))\le1 .
\]
Conversely, a cost bound lets us compute an $m$ with $g(m)>K2^j$.
Markov's inequality makes this a valid deadline.
For a proposed index of $g$, totality, the order and sign conditions, unboundedness and success of all finite tests together are $\Pi^0_2$.
Indeed each horizon needs only finitely many values of the table, and each prescribed lower bound needs one witnessed larger value.
Quantifying over the index and $K$ gives $\Sigma^0_3$.

\subsection{Computable descriptions}

A \emph{computable presentation} is a total program on finite histories with finite child lists, discrete actors and leaf indications, and rational fast Cauchy names for all split probabilities, reference matrices and leaf outputs.
The finite seed is the list at depth zero.
Zero-probability children are allowed, with default data off the positive histories.
Names may, for example, have successive differences bounded by $2^{-s-1}$ from precision $s$ to $s+1$, in each real coordinate.

For a proposed program, totality of the discrete responses and all name queries is $\Pi^0_2$.
Every listed name, even on an unused child, must obey the fast Cauchy bounds and the fixed coordinate boxes.
At each positive history the probabilities must be nonnegative and sum to one.
The weighted split equation avoids division by a child probability.
The inactive equations and validity of the child's continuation are required only for children of positive weight.
Strict positivity of all weights along a finite path is semidecidable. Hence a violation of a closed local condition on a positive history has a finite witness.
Bounded dummy names on null subtrees contribute zero to every finite weighted sum.

Finally, for each $j$ there must be a depth $m$ at which
\[
 \Pw(T>m)<2^{-j},\qquad \|J_\Phi-S_m\|_1<2^{-j}.
\]
Strict inequalities have finite certificates from approximations.
They are necessary by positivity and the trace of the omitted sum, and imply almost sure termination and exact equality by convergence.
The condition on an index is $\Pi^0_2$, giving the claimed $\Sigma^0_3$ upper bound.

\subsection{Hardness under the same promise}

The moment lower bounds require only one unrestricted choice.
For a $\Sigma^0_2$ predicate $\exists n\,\forall j\,R(e,n,j)$ with primitive recursive $R$, the first symbol specifies $n$.
All later symbols must be zero, and the tree tests the $j$th requirement on the $j$th subsequent symbol.
If the predicate is false, the channel lies outside even $L$.
For a successful $n$, only the first side test can have large depth depending on $n$. All later choices use $t=1/5$.
The deterministic checks may take increasingly many instructions, but the overhead per subdivided edge is bounded.
A path finishing at ordinary transition $l$ has depth at most $c_n+cl$, and the probability of reaching that transition is at most $4^{1-l}$.
For $1<b^c<4$, the series $b^{c_n}\sum_{l\ge1}4^{1-l}b^{cl}$ is finite.
The other channel branches have bounded cost. This proves both moment lower bounds.

For a $\Sigma^0_3$ predicate $\exists n\,\forall j\,\exists k\,R(e,n,j,k)$ the first symbol again specifies $n$, and the subsequent symbols supply the witnesses $k$.
Whenever a branch exists, there is a computable one. A program with a suitable $n$ as a constant can search for each witness.
We do not need to find that $n$ uniformly.

Along this branch the graph data and finite side interpolations are computable.
The only remaining dependence on the infinite branch is through the matrices $Z_j$ of \sect{sec:residual}.
Simulation of $N$ ordinary edges with all their side branches completed leaves trace at most $4^{-N}$, which by positivity bounds the error in every matrix entry.
Since $y_j\ge7\tau_0/8$, division for the residual states is effective.
The reference entries are bounded away from zero by \eq{eq:encode}, and matrix square roots on positive contractions are computable by uniform polynomial approximation.
One can keep fixed finite interpolation lists, including outcomes of probability zero.

Padding also preserves computability without requiring a test for equality to zero.
Under local preprocessing \eq{eq:pad} the new maximally mixed input maps to a density dominating a fixed positive multiple of the old maximally mixed input.
Equivalently, a local completely positive transformation acts on each conditional reference or output factor before renormalization.
Its trace on a normalized reference is bounded below by that same multiple.
Reweighting each split by the ratio of the new child and parent traces preserves zero weights and gives computable local names after padding.

Finally, for a computable finite-list presentation the surviving probability is uniformly computable at each depth.
If termination is almost sure, a dovetailed search over depths and precisions finds a depth at which this probability falls strictly below any given positive rational.
Thus the positive witnesses also give computable tails. Negative instances again lie outside $L$.
This completes the proof of \thm{thm:cost}.

An integer upper bound on the mean gives a computable tail bound.
The inclusions and the strict hierarchy of complete degrees therefore put the finite-mean class strictly between $F$ and the computable-tail class, which in turn lies strictly below $A$.
The two $\Sigma^0_3$-complete conditions also define distinct classes, as we show in \sect{sec:effect}.

Requiring termination on every path, even a null path, changes the conclusion.
For finite branching, K\"onig's lemma gives bounded depth.
For a well-founded countably branching tree we argue by induction from the leaves.
At each node \lem{lem:bary} supplies a finite barycenter of actual child references and conditional matrices.
By induction the selected continuations have finite realizations, hence a finite maximum depth.
The same argument applies to a countable seed. This convention gives precisely $F$.

\subsection{Computing a protocol versus bounding its tail}\label{sec:effect}

\begin{proposition}\label{prop:present}
On the reduction family a computably presented realization in $A$ exists exactly when the source tree has a computable branch. Some channels with a finite exponential moment have no computably presented realization.
\end{proposition}
\begin{proof}
We have already constructed a computable presentation from a computable branch.
Conversely, given a computable finite-list presentation, we can enumerate the positive finite histories and compute their reference entries even after undoing the padding.
Local input processing applies a fixed computable completely positive map to each reference, with the appropriate dimension factor for normalized Choi matrices.
Applying it to the \emph{unnormalized} history matrices lets us semidecide strict positivity of the new trace.
We normalize only on the enumerated histories, so we never need to decide whether a denominator vanishes.

The second hit of \lem{lem:hits} has a positive atom at some finite depth.
We fix one such history as a constant in the program.
From that history, positive probability of a finite ordinary word is semidecidable by \lem{lem:open}. The program dovetails the strict tests on positive finite descendants.
Starting at $B$, the program searches for a complete positive extension through the next return to $B$.
Such an extension exists by \sect{sec:word}, so iteration computes an infinite valid branch.
Here, as in \lem{lem:bounded}, we need no uniform way of selecting the starting hit from the channel code.

For the separation we consider binary strings $s$ subject to the following rule for $i<|s|$. If program $i$ on $i$ returns a bit within $|s|$ steps, then $s(i)$ must differ from that bit.
This primitive recursive tree has a branch obtained by opposing each eventual bit and choosing arbitrarily elsewhere.
Diagonalization excludes computable branches. Yet every symbol is bounded by one, so geometric decay on ordinary edges and bounded side work give a finite exponential moment.
This also separates computable tails from computable presentations.
\end{proof}

\subsection{Finite moments without an exponential tail}\label{sec:moments}

The two $\Sigma^0_2$ rows of Table~\ref{tab:degrees} also describe different channel sets.
A long sequence of ordinary waits is exponentially unlikely. The cost that matters is incurred on the side branch, which receives a fixed fraction of the mass \emph{before} those waits begin.

\begin{lemma}[Cost of a small initial mean]\label{lem:forced}
Consider any almost surely terminating realization of the unpadded channel in \eq{eq:flags}. At a positive marked event of \sect{sec:word} at $B$, let $\bar t$ be the conditional mean in \eq{eq:sideweight}. With $T$ measured from the start of the original protocol,
\[
 \Pw(T>m\mid\text{marked event})\ \ge\ \tfrac1{30}-5^m\bar t
 \qquad(m\ge0).
\]
\end{lemma}

\begin{proof}
We condition on the marked event at the hit and retain the whole future.
From that hit we stop the process according to \eq{eq:sigma} and project to the marker and six cycle coordinates.
The initial mean is zero. The initial $\mathcal{V}$ also vanishes even if Alice's position is random, since Bob's triple is zero.

The sink event has probability $1/8$. Elsewhere the odd coordinates vanish at the cut.
The list outcomes at $B$ contribute $-\bar t/4$ both to the marker mean and to the mean coordinate sum, by \eq{eq:lists} and the list mass $1/2$.
The side test contributes $\bar t/8$ to each, and ordinary tests and crossings contribute zero.
Thus conditional on the sink event both means equal $\bar t$.
At a sink terminal, writing $M$ for its marker,
\[
 1+\sum_i x_i\le 3\one_{\{\mathcal{V}>0\}}+2M .
\]
Indeed the sum is $-1$ on marker-zero axis terminals, at most one on marker-one terminals, and at most two everywhere. Hence the probability of a sink terminal with $\mathcal{V}>0$ is at least $(1-\bar t)/24\ge1/30$. At each such terminal $\mathcal{V}\ge1/16$.

Off the sink $\mathcal{B}(x_\infty)=0$ in the notation of \eq{eq:barrier}. At the sink $\mathcal{B}\le2M$, so $\E \mathcal{B}(x_\infty)\le\bar t/4$.
Iterating \eq{eq:growth} gives $\E \mathcal{V}(x_m)\le(5^m-1)\bar t/16$ at $m$ steps after the hit.
If the original protocol has stopped by absolute time $m$, the projected process is already constant by this relative time.
Markov's inequality bounds the mass of the indicated terminals already reached by $5^m\bar t$. Subtracting this mass gives the claim.
\end{proof}

\begin{proposition}[A hierarchy of stopping costs]\label{prop:moments}
For every rational $0<\theta<1$ there is a real rational separable channel with a computably presented realization satisfying
$\E\exp(c T^\theta)<\infty$ for some $c>0$. No realization satisfies
$\E\exp(c T^\gamma)<\infty$ for any $\gamma>\theta$ and $c>0$.
The square signature is independent of $\theta$.
\end{proposition}
\begin{proof}
The case $\theta=1/2$ illustrates the construction.
We force the successive choices $2,4,16,256,\ldots$, each the square of its predecessor.
In the forward protocol the probability of reaching a choice is exponentially small in the preceding number, while the worst-case depth of its side test grows linearly in the new number.
Taking the square root of the depth puts the two estimates on the same scale.

More generally, let $\theta=u/v$ for positive integers $u<v$.
A fixed counter program with $u,v$ in its initial counters admits just the sequence
\[
 b_0=1,\qquad b_{i+1}=\lceil v b_i/u\rceil,\qquad k_i=2^{b_i}.
\]
Here $k_i$ is the number chosen at stage $i$ and the $b_i$ are internal exponents. In particular
$k_{i+1}\ge2k_i$ and $k_i^{1/\theta}\le k_{i+1}<2k_i^{1/\theta}$.

The program checks each number \emph{after} the end symbol.
It stores the current exponent and makes a working copy.
Starting at one, it doubles a temporary counter once per unit of the copy by transferring each unit twice to a spare counter and interchanging their roles.
Simultaneous decrements compare the result with the claimed number, and any discrepancy leads to rejection.
Repeated addition and division with remainder give the next exponent, with copies of $u,v$ retained.
These loops terminate. On valid choices their total cost is $O_{u,v}(k_i)$, since the doublings cost a geometric sum and the exponent update costs $O_{u,v}(1+b_i)$.
The control and number of counters are fixed. This specializes the tree test in \sect{sec:program} without changing the split rules.

Let $l_i$ count the subdivided ordinary edges before the visit to $B$ at stage $i$. For $i\ge1$,
\[
 k_{i-1}\le l_i=O_{u,v}(k_{i-1}),\qquad
 k_{i-1}\le k_i^\theta<2^\theta k_{i-1}.
\]
The first estimate uses the waits and the doubling of successive numbers.
In the forward protocol all paths finishing during stage $i$ have depth at most $C(1+l_i+k_i)$, including the growth steps of \eq{eq:grow}. Thus $T^\theta\le C'(1+l_i)$ on these paths. The probability of reaching the stage is at most $4^{-l_i}$. Taking $cC'<\log 4$ gives the finite moment by summation over the strictly increasing $l_i$. The branch is computable, so the presentation argument above applies.

For the converse, a protocol has some freedom at the last visit to $U$ in each stage.
It can put a very small weight $p$ on the correct end and assign all remaining weight to a wait with scalar zero. That part of the graph may wait forever.
Reducing the chance of reaching the next stage in this way lowers the initial mean and hence raises the cost of the \emph{current} stage.

For an arbitrary terminating realization let $M_i$ be the probability of the marked event at stage $i$ along the valid word, and let $t_i$ be the corresponding mean $\bar t$.
Initially $M_0\ge\rho$. Suppose $M_i>0$. The first $k_i$ waits are forced, because any earlier positive end would extend to a different valid sequence. At the next visit to $U$ the incoming scalar mean is $2^{k_i}t_i>0$. A positive wait with positive updated mean would again extend to a different valid sequence, by \sect{sec:word}. Any wait there thus contributes zero to the incoming scalar mean. If $p_i$ is the normalized end weight in \eq{eq:cancel}, then
\begin{equation}\label{eq:thin}
 0<2^{k_i}t_i=p_i\bar w_{\rm end}\le p_i,\qquad
 M_{i+1}\ge M_i p_i\,8^{-(l_{i+1}-l_i)} .
\end{equation}
Indeed the end crossing has relative weight $p_i/4$, and every other transition on this stage has relative weight at least $1/8$. This also proves inductively that $M_i>0$ for all $i$.

Let $H_i=-\log M_i$ and $L_i=\log(1/t_i)$, with natural logarithms. By \eq{eq:thin},
\[
 k_i\log 2+\log(1/p_i)\le L_i,\qquad
 H_{i+1}\le H_i+C_1 L_i ,
\]
since $l_{i+1}-l_i=O_{u,v}(k_i)$. At $m_i=\lfloor L_i/(2\log 5)\rfloor$ the error term in \lem{lem:forced} is at most $\sqrt{t_i}$. Thus $\Pw(T>m_i)\ge M_i/60$ for all large $i$.
If $K=\E\exp(cT^\gamma)<\infty$ for $\theta<\gamma\le1$, we obtain
\[
 c m_i^\gamma\le H_i+\log(60K),\qquad
 L_i\le C_2(1+H_i)^{1/\gamma},\qquad
 1+H_{i+1}\le C_3(1+H_i)^{1/\gamma}.
\]
The constants are independent of $i$. Taking logarithms and iterating gives $\log(1+H_i)=O(\gamma^{-i})$ for $\gamma<1$ and $O(i)$ for $\gamma=1$. Yet
\[
 \log(1+H_i)\ge\gamma\log k_i-O(1)
 \ge\gamma(\log 2)\,\theta^{-i}-O(1),
\]
a contradiction. Larger exponents imply a finite exponential moment and are excluded as well. The event bounds under the local maps in \sect{sec:promise} transfer both assertions to square padding.
\end{proof}

In particular, one channel admits a realization with every polynomial moment finite and admits no realization with a finite exponential moment.

For each fixed rational $0<\theta\le1$ the class admitting some finite $\E\exp(cT^\theta)$ is $\Sigma^0_2$-complete.
For the upper bound we apply $g(t)=b^{\lfloor t^\theta\rfloor}$ with rational $b>1$ in \lem{lem:cost}.
Rounding changes the cost by at most a factor $b$, and integer power comparisons compute the exponent.
The exponential-moment reduction in \sect{sec:cost} gives hardness since its negative instances exclude $L$.

\section{Finite implementation and closure}\label{sec:closure}

Every channel in our tree reduction admits arbitrarily good finite approximations.
To classify membership in the closure we need negative instances for which even a sequence of \emph{unrelated} finite trees fails.
A deterministic computation will suffice, provided we can recover each of its steps from approximate terminal data.

\begin{theorem}\label{thm:finite}
Membership in $F$ is $\Sigma^0_1$-complete. Membership in $C$ and in $C\setminus F$ is $\Pi^0_1$-complete.
The lower bounds hold for real rational separable channels at the common fixed signature.
\end{theorem}

\subsection{Two rules at a halt}

We start with a fixed deterministic universal counter program with a dummy start.
There is no choice of a number, so the side edge, marker coordinates and scalar $w$ disappear.
We retain the subdivision, counter boxes, ordinary lists and matrix tests, now with one label per matrix test.
The two rules differ only in the list allowed at a halting vertex.
\[
 \begin{array}{cl}
 +& P_h(z)\ \text{for every incoming }h\text{ and cube vertex }z,\\
 -& \text{the empty list}.
 \end{array}
\]
The dummy start prevents a halting label with Alice position $a_0$.
Each label set specifies a channel by \eq{eq:flags}.
Under $+$ the forward simulation stops at a halt by interpolation.
For an infinite run under either rule the continuation probability of $1/4$ per edge gives almost sure termination.

Conversely, a finite protocol under $+$ forces a halt because the number of remaining Bob splits decreases at each ordinary crossing.
A crossing already at a halting point needs no further splits and supplies the base case.
Under $-$ no finite protocol exists.
This recovers the finite computation result of \cite[Thm.~1]{DFRfinite} with rational supports. We must still show that deleting the halting list also rules out approximation when the machine halts.

\subsection{Stability of the graph cut under unrelated approximations}

For rule $-$ we call a root \emph{viable} if it is a limit of roots of finite split trees in a common bounded box whose expected leaf distance to the graph terminal set tends to zero.
Distance is Euclidean in the signed coordinates, and intermediate positions need only be bounded and satisfy the affine normalizations.
At fixed Bob position the section of viable Alice roots is convex.
Indeed, before forming a finite Alice mixture we can translate Bob's positions throughout each approximating tree by the vanishing discrepancy at its root.
This preserves the splits and changes leaf distances by $o(1)$.

We will pass to the limit at a cut. Selecting paths with small conditional error is useful for identifying the limiting positions, but conditioning on the entire selected path could destroy the split equations.

\begin{lemma}[Retained histories]\label{lem:retained}
Suppose a sequence of bounded finite split trees has mean terminal distance tending to zero to a compact allowed set.
At any sequence of cuts, the limiting first and mixed moments, after passing to a subsequence, can be represented by a finite mixture of limiting cut positions with full conditional subtrees of vanishing mean terminal distance.
\end{lemma}
\begin{proof}
We work with finite branching, which \prop{prop:width} supplies for physical approximants.
For terminal distance $Z$ let $\delta\downarrow0$ with $\E Z\le\delta^3$.
A path is good if at every node on it the original conditional expectation of $Z$ is at most $\delta^2$.
Stopping at the first violation bounds the probability of bad paths by $\delta$.
On a good path the terminal bi-affine identities and upper bounds hold at every node up to $O(\delta^2)$ by conditioning, since the functions are Lipschitz on the common bounded box.

We restrict to good paths only in forming the \emph{unnormalized} cut moments of $1,X,\beta,X\otimes\beta$ (or the corresponding full positions).
The omitted mass changes these moments by $O(\delta)$.
Carath\'eodory's theorem reduces the list to bounded size, preserving the mass coordinate and selecting actual cut nodes on good paths.
Along a subsequence the positions and weights converge. Terms of zero limiting weight can be discarded.
At each selected node the original conditional error is small. We therefore retain its entire conditional law, including paths that later violate the tolerance.
\end{proof}

\begin{lemma}[Viable successors]\label{lem:stable}
Under rule $-$, viability of a true nonhalting configuration implies viability of its true successor. A halting configuration cannot be viable.
\end{lemma}

\begin{proof}
We first extend the orientation bound of \lem{lem:line} to viable roots.
Suppose the limiting root has $\beta_i=r<0,\ \beta_j=1-r$ for $f=(i,j)$.
For $0<c<-r$ we stop each approximant at a leaf or at the first exit from $\{\beta_i<-c,\ \beta_j>1/2\}$.
At a retained interior node, the approximate identities \eq{eq:inc} imply that all blocks except $f$ are $O(\delta^2)$ and $\mu_f=1+O(\delta^2)$.
A Bob exit preserves this mass, forcing vertex coordinates off the line to be $O(\delta^2)$.
Exit through $\beta_j\le1/2$ thus gives $\beta_i\ge1/2-O(\delta^2)$, and the other exit already gives $\beta_i\ge-c$.
A retained leaf cannot stay inside, since the closed region contains no terminal with the required incidence and orientation.
Boundedness makes the lost mass negligible. Taking the mean at the cut gives $r\ge-c$, a contradiction.

We now return to a limiting root with $\beta=e_i$.
Here the cut is at the first $\beta_i\le\delta$ or at a leaf.
A retained leaf before crossing has $\beta_i>\delta$ and is within $\delta^2$ of an allowed point.
Terminal vertex entries lie in $\{-1,0,1,2\}$, so such a leaf limits to a vertex list point at $i$ or an outgoing test.
At a crossing the parent has $\beta_i>\delta$, making all nonincident Alice blocks $O(\delta)$ by \eq{eq:inc}. Bob moves, preserving these blocks.
After applying \lem{lem:retained}, we pass to a further subsequence on which each retained term is always a crossing or always a leaf.
Each positive limiting crossing is viable. The exact limiting incidence relations and the viable line bound give the four cases of \lem{lem:exit}.

The limiting moments eliminate incoming crossings and equate the mass and Alice mean of each outgoing test and crossing.
The mean of the finitely many viable successor positions at fixed Bob is viable by convexity.
Thus \eq{eq:cancel} and \eq{eq:variance}, with the scalar omitted, force the genuine deterministic successor to be viable.
At a halt the empty list cannot supply the required incoming mass.
\end{proof}

\subsection{Stability of the two flag hits}

It remains to connect viability to the physical approximants. At the first cut we select a subtree in each approximant. Only the graph labels and one auxiliary flag can retain positive conditional mass in the limit. At the second cut we select a smaller subtree in which the conditional mass of that flag tends to zero.

\begin{lemma}\label{lem:stableflag}
If the channel for rule $-$ is in $C$, its graph start is viable.
\end{lemma}

\begin{proof}
In each finite approximant we assign a nearest allowed full reference position to every product leaf.
The expected distance tends to zero. Indeed, the product states form a compact space, and leakage is bounded away from zero on closed sets whose positions stay a positive distance from the allowed union.
The mean leakage tends to zero.

The mass assigned to $V$ stays bounded away from zero.
Otherwise a subsequence with vanishing assigned mass would have a weak limit of product leaf laws with zero leakage and expected $V$ flag probability $\rho$.
Each supported product has a definite flag, and the apex pair $(0,1)$ is separated from all other types.
Thus a neighborhood assigned to $V$ would have positive limiting mass, a contradiction.

We apply the good-path estimate of \lem{lem:retained} to the full allowed set, cutting at the first $\alpha\le\delta$ or at a leaf.
Good paths assigned to $V$ must cross.
Since the first-crossing subtrees are disjoint, summing their contributions shows that at least one such crossing node has original conditional $V$ mass bounded below by a fixed positive constant.
At its parent $\alpha>\delta$ gives $\zeta\le1/2+O(\delta)$ by \eq{eq:apex}. Alice's crossing leaves $\zeta$ unchanged.
At the child the conditional $V$ mass and the error bound give $\zeta$ bounded away from zero, while $|\alpha|\le\delta+O(\delta^2)$.
Thus $X\to a_0$. Only $V,H$ can retain nonvanishing conditional mass, since all other allowed points have $\alpha\ge1/2$.
The original conditional trees therefore have vanishing mean distance to the smaller $V,H$ union.

We repeat the good-path estimate for this smaller set with a fresh $\delta\downarrow0$.
The mass assigned to $H$ is bounded below since the root has $\zeta\le1/2+o(1)$ and only $V$ has $\zeta=1$.
On a good path assigned to $H$ we stop at the first $\zeta\le\delta$.
Throughout this path $\alpha=O(\delta^2)$.
At the preceding node $\zeta>\delta$ forces $X=a_0+O(\delta)$ by \eq{eq:apex}, unchanged in Bob's move.
At the child the mixed initial-tag equations of \lem{lem:hits} hold up to $O(\delta^2)$, so $\beta\to e_s$.
The remaining conditional $V$ mass tends to zero by the small $\zeta$.
The full conditional subtree now has vanishing mean distance to the graph set.
We remove the apices by the affine maps
\[
 X\longmapsto X+\alpha a_0,\qquad
 \beta\longmapsto\beta+\zeta e_s .
\]
They restore the mass normalizations, preserve the splits and fix all graph terminals.
The resulting sequence witnesses viability at the start.
\end{proof}

\begin{proof}[Proof of \thm{thm:finite}]
If the computation halts, finitely many applications of \lem{lem:stable} from the viable start of \lem{lem:stableflag} would make the halting configuration viable.
Thus halting excludes closure under $-$.
Together the two rules give the following membership table.
\[
 \begin{array}{lcc@{\qquad}cc}
 \toprule
 &F_+&C_+&F_-&C_-\\
 \midrule
 \text{halts}&1&1&0&0\\
 \text{runs forever}&0&1&0&1\\
 \bottomrule
 \end{array}
\]
Enumeration over $r$ in \prop{prop:width} gives the c.e. upper bound for $F$.
The distance algorithm of \sect{sec:distance} enumerates the complement of $C$, hence also the complement of $C\setminus F$ by union with $F$.
The table gives the matching lower bounds.
\end{proof}

At the common signature $F_r\subsetneq F$ for every $r$ by decidability at bounded depth.
A nonhalting $+$ instance lies in $A\setminus F$, a well-founded tree in \eq{eq:main} gives a member of $C\setminus L$, and a halting $-$ instance lies in $S\setminus C$.
Also $A\setminus F$ and $L\setminus F$ are $\an$-complete, and $C\setminus A$ and $C\setminus L$ are $\coan$-complete, by \eq{eq:main} and intersection with arithmetical predicates.

\section{Independent approximation and computable distance}\label{sec:distance}

The preceding proof relies on detecting positive distance from the closure. The schedule theorem also calls for a computable depth bound when each accuracy can have its own tree.
Both follow from a uniform estimate on independent approximation.

Sharper rates are known. At fixed dimensions DFR \cite[Thm.~1 and Cor.~3]{DFRapprox} gives
$O(\epsilon^{-1}\log(1/\epsilon))$ turns, $O(\epsilon^{-1})$ for qubit inputs, and effective distance brackets for algebraic instruments.
Theorem~1.1 of \cite{Diamond} gives an error bound of $C(d_1,\ldots,d_k)/n$ in $n$ turns.
We give a direct cubic bound by smoothing a finite average of iterated concavifications. This makes the proofs of \thm{thm:rate} and \thm{thm:finite} independent of these preprints.

\begin{proposition}[An elementary round bound]\label{prop:modulus}
For $k$ laboratories use $D=\prod_i d_i$, $d=\max_i d_i$ and $m=\max(1,d^2-1)$.
Given $0<\eta\le1$ put
\begin{equation}\label{eq:modulus}
 t=\frac{\eta}{4k},\qquad h=\frac{t}{2dm},\qquad
 N=\left\lceil\frac{200km}{\eta h^2}\right\rceil,\qquad R=N+k-1 .
\end{equation}
Then, independently of the output dimensions,
\begin{equation}\label{eq:approx}
 \sup_{\Phi\in C}\dist_\diamond(\Phi,F_R)\le D\eta .
\end{equation}
\end{proposition}

\begin{proof}
We prove the estimate one linear functional at a time.
For a Hermitian tester of operator norm at most one on normalized Choi matrices, let $v_0$ be the largest payoff over product extensions of a given reference tuple.
Let $C_i f$ denote the supremum of the mean of $f$ over splits in block $i$ with that block's mean fixed.
The best depth-$j+1$ payoff is then $v_{j+1}=\max_i C_i v_j$, since randomizing the choice of actor cannot improve a linear supremum.
The $v_j$ increase, have absolute value at most one and are upper semicontinuous by compactness of the finite-depth relations.
Their supremum is the least separately concave majorant of $v_0$.
Indeed, finite Jensen inequalities pass to the limit, while any such majorant dominates every iterate by the recursion.
At the maximally mixed root the supremum gives the support function of $C$.

Averaging over depths gives a function that changes little under any one concavification.
For $f=N^{-1}\sum_{j<N}v_j$, the trivial split gives the lower bound and averaging the separate suprema gives the upper bound in
\[
 f\le C_i f\le\frac1N\sum_{j<N}C_i v_j
 \le f+\frac{v_N-v_0}{N}\le f+\frac2N .
\]
Each $C_i f$ is concave in block $i$ and upper semicontinuous by compact convexification of the hypograph truncated below at $-1$.

To turn this uniform error into a bound on curvature, we smooth inside the state space.
We center each density at $I/d_i$ and use Hilbert--Schmidt orthonormal coordinates on the traceless Hermitians.
Each coordinate receives independent noise $Z$ of density $h^{-1}\kappa(u/h)$, where
$\kappa(u)=35(1-u^2)_+^3/32$.
The smoothing operator is $Sf(x)=\E f((1-t)x+Z)$.
Block noise has operator norm at most $\sqrt m h\le t/(2d)$.
Hence each perturbed density is
$(1-t)\sigma_i+t(I/d_i+Z_i/t)$, uniformly inside the state space.
Convolution is valid on a neighborhood of the domain by extending the integrands by zero outside it.
Direct integration gives $\int\kappa=1$, $\|\kappa'\|_1=35/16$ and
$\|\kappa''\|_1\le(35/16)(6+12+6)<100$.
The first derivative vanishes at the endpoints. Mixed partials cost at most $(35/16)^2/h^2$, so every second partial of the product kernel has $L^1$ norm at most $100/h^2$.

Now $S(C_i f)$ is concave in block $i$.
Each entry of the block Hessian of $S(f-C_i f)$ is bounded in absolute value by $200/(Nh^2)$, by differentiation of the convolution.
With $K=100m/(Nh^2)$, subtracting $K\|x\|^2$ therefore restores separate concavity.
Since $\|x\|^2\le k$, a separately concave majorant of $v_0$ is
\[
 Sf(x)-K\|x\|^2+kK+2kt .
\]
To verify the majorization, we mix each optimizing local extension with an arbitrary extension of the added density.
The original product retains weight $(1-t)^k$, so the payoff loss is at most $2(1-(1-t)^k)\le2kt$.

At zero we have $Sf(0)\le\E v_{N-1}(Z)\le v_R(0)$ by successive concavification for the $k$ independent mean-zero noises.
This inequality uses Jensen at each split and needs no measurable choice of optimizers.
Equation~\eq{eq:modulus} gives $N=\lceil12800\,k^3d^2m^3/\eta^3\rceil$ and $kK+2kt\le\eta$.
Thus in every dual trace direction the support error is at most $\eta$.
Separation from the compact convex set $F_R$ enlarged by a trace-norm ball gives the same bound for normalized Choi trace distance.

For any linear map $\Delta$,
\begin{equation}\label{eq:diamond}
 \|J_\Delta\|_1\le\|\Delta\|_\diamond\le D\|J_\Delta\|_1 .
\end{equation}
The first inequality tests the maximally entangled input.
For the other, a singular value decomposition reduces the supremum to rank-one test inputs $|u\rangle\langle v|$ with unit vectors.
Each vector comes from the normalized maximally entangled vector by a reference-side operator of Hilbert--Schmidt norm $\sqrt D$.
Multiplication on the two sides gives the factor $D$.
The two reference ranges together have dimension at most $2D$, so this ancilla size suffices for the supremum.
This proves \eq{eq:approx}.
\end{proof}

\begin{corollary}\label{cor:distance}
The common diamond distance to $F,A,L,C$ is uniformly computable.
The promise of distance zero or at least a positive computable $\epsilon_0(x)$ is decidable, including for varying dimensions.
\end{corollary}
\begin{proof}
Density gives the common distance.
For a rational error tolerance $\epsilon>0$ let $\eta=\min(1,\epsilon/(2D))$.
Bisection in $[0,2]$ gives a rational enclosure $[l,u]$ of the distance to $F_R$ of width at most $\epsilon/2$.
Each comparison quantifies over the compressed tree and seed of \prop{prop:width} and all unit vector pairs of \eq{eq:diamond}.
Writing the trace norm as the trace of the positive square root of $X^*X$ reduces the comparison to real quantifier elimination in finitely many variables.
By \eq{eq:approx} the interval
\[
 [\max(0,l-D\eta),u]
\]
encloses the desired distance with width at most $\epsilon$.

Under the promise we can compute a positive rational lower bound on $\epsilon_0(x)$.
A strictly narrower enclosure decides the question according to whether it contains zero.
Thus no undecidable language, such as the halting problem, admits a total computable promise-preserving reduction to this problem.
The procedure gives decidability without an efficiency guarantee.
\end{proof}

This leaves two inverse questions. How deep must an exact finite protocol be, and how much precision is needed to detect a positive distance?
We fix the common signature of the reductions and an effective binary encoding.
Let $B_F(n)$ be the largest minimum exact depth among members of $F$ of length at most $n$.
For inputs of length at most $n$ outside $C$, let $B_C(n)$ be the largest first index $j\ge0$ at which the preceding enclosure of width at most $2^{-j}$ has a positive lower endpoint.
We fix the bisection convention and assign zero to empty maxima.

Both functions have Turing degree exactly $\mathbf 0'$.
A halting oracle decides the membership filters by \thm{thm:finite}, after which finite searches find the maxima.
Conversely any total majorant of $B_F$ decides $F$ by a bounded-depth test.
A majorant of $B_C$ decides $C$ by checking \emph{all} precisions through the bound, since the enclosures need not be nested.
Thus any such majorant computes $\mathbf 0'$.
The second obstruction concerns the precision needed to recognize positivity even when the distance is computable.

\section{An exact positive threshold}\label{sec:threshold}

An interval algorithm can certify a strict inequality as soon as the interval misses the threshold.
What if the distance equals the threshold?
We reduce membership in the closure to equality at any rational interior threshold.
The key is to make equality in a separability bound force preservation of the entire input, even when it is entangled with a reference.

\begin{theorem}\label{thm:threshold}
For each fixed rational $0<a<2$, deciding $\dist_\diamond(\Psi,C)=a$ or $\dist_\diamond(\Psi,C)\le a$ is $\Pi^0_1$-complete.
The comparison $\dist_\diamond(\Psi,C)>a$ is $\Sigma^0_1$-complete.
The reductions have fixed dimensions for each $a$ and use entangled outputs.
\end{theorem}

\begin{proof}
The new channel has two flagged outcomes. On one it applies the channel under test. On the other it returns the input and supplies an entangled state whose distance from separable states sets the threshold.

Let $h\ge2$ be an integer with $2(1-1/h)>a$ and set $p=a/[2(1-1/h)]$.
For a square bipartite channel $\Phi$, let $\Xi(\Phi)$ announce the same bit in two local flag registers.
With probability $1-p$ it announces zero, applies $\Phi$ and appends local zero states on the ancillary registers.
With probability $p$ it announces one, returns the input unchanged and appends the maximally entangled density
$\Omega_h=h^{-1}\sum_{i,j}|ii\rangle\langle jj|$.
This preserves rationality. We claim that
\begin{equation}\label{eq:threshold}
 \dist_\diamond(\Xi(\Phi),C)\ge a,\qquad
 \dist_\diamond(\Xi(\Phi),C)=a\ \Longleftrightarrow\ \Phi\in C .
\end{equation}

If $\Phi\in C$, an approximant in the closure results from replacing $\Omega_h$ by the publicly preparable state
$h^{-1}\sum_i |ii\rangle\langle ii|$.
The difference has eigenvalue $1-1/h$ on the entangled ray and $-1/h$ on the other $h-1$ diagonal directions.
Tensoring with the identity channel gives diamond error $2p(1-1/h)=a$.

For the lower bound we start with a nearest channel in the compact set $C$.
Alice can read her flag and broadcast it, after which both parties rewrite their flags accordingly.
This operation preserves $C$, fixes the target and cannot increase the error.
Let $Y$ be the candidate's normalized Choi block on the identity flag, $s=\Tr Y$, and $P=J_{\id}\otimes\Omega_h$.
The identity Choi state is a pure product across laboratories.
Separability and the largest squared Schmidt coefficient of $P$ imply $\Tr(PY)\le s/h$.
The trace discrepancy on the other flag costs at least $|p-s|$.
Testing the identity block against $2P-I$ gives the lower bound
\[
 |p-s|+p+s-2\Tr(PY)\ \ge\ |p-s|+p+s-2s/h .
\]
Subtracting $a$ from the right side gives
\[
 \begin{cases}
 2(p-s)/h,&s\le p,\\
 2(s-p)(1-1/h),&s\ge p .
 \end{cases}
\]
Thus equality forces $s=p$, exact agreement on the other block, and $\Tr(PY)=p/h$.

Why does equality preserve the input? In a decomposition of $Y$ into weighted unit pure product states, projection of the two local vectors onto their respective identity Choi rays gives ancillary vectors $u,v$ in each summand.
The squared overlap of that product with the target ray is at most
$\|u\|^2\|v\|^2/h\le1/h$ by Cauchy--Schwarz.
Saturation of the average requires both projected norms to equal one in every positive summand.
After discarding ancillas the identity block is therefore precisely $pJ_{\id}$.
Thus the instrument preserves the input on this outcome, even in the presence of a reference.

We have obtained in $C$ a flagged instrument with maps $(1-p)\Phi$ and $p\,\id$.
On the identity outcome the parties can try again. They stop after $n$ attempts and return the input if all have failed.
For each fixed $n$ this composition lies in $C$, by approximating each use with finite protocols, processing the flags locally and applying contractivity.
Its channel is $(1-p^n)\Phi+p^n\id$ and has error at most $2p^n$ from $\Phi$.
Taking the limit gives $\Phi\in C$ and proves \eq{eq:threshold}.

The complements of equality and weak comparison are c.e. by Corollary~\ref{cor:distance}.
The same reduction from $C$ proves both lower bounds, and complementation gives the strict upper-side comparison.
No gap is promised on the negative instances.
\end{proof}

\section{One family for all groupings of the laboratories}\label{sec:group}

The reductions so far involve two laboratories.
To make the same instance work for every nontrivial grouping of many laboratories, we need a copy of the original problem across every cut.
For $k\ge2$ we place a copy of a square bipartite channel $\Phi$ of local dimension $d$ on each directed edge $i\to i+1$ of a cycle.
The first port is at $i$ and the second at $i+1$, with indices modulo $k$.
Let $\rv_k(\Phi)$ denote the tensor product with the ports so ordered.
At $k=2$ the two opposite links use distinct ports.
Each party has square local dimension $d^2$, independent of $k$.
Real rationality and full separability are preserved, and the construction is invariant under cyclic rotation.

\begin{proposition}\label{prop:group}
For every partition $\mathcal P$ into at least two nonempty groups with joint operations allowed inside a group, the positive and negative instances of \thm{thm:main} and \thm{thm:finite} transfer simultaneously to $\rv_k(\Phi)$.
The same holds for the stopping-cost lower bounds of \thm{thm:cost}.
Writing $F_{\mathcal P}$ for the grouped finite protocols,
\[
 \dist_\diamond(\Phi,F)\ \le\
 \dist_\diamond(\rv_k(\Phi),F_{\mathcal P})\ \le\
 k\,\dist_\diamond(\Phi,F).
\]
\end{proposition}

\begin{proof}
Since the cycle is connected, some link crosses the partition.
A bipartition into unions of whole groups can therefore put its endpoints on opposite sides.
Each side can simulate all operations within it, feed product states to the other ports and discard their outputs.
This recovers $\Phi$. Fixed preprocessing and discarding preserve the common prefix requirement, and the change of input affects stopping probabilities by at most a fixed dimension factor.
Contractivity gives the lower distance bound.

Conversely, the parties can run separate copies with independent seeds and serialize their actions.
For $L$ they interleave one split per copy per sweep. Identical copies have common truncation depths and their product readouts converge.
For $A$ a sum of finitely many almost surely finite times is almost surely finite.
On product probes the stopping times can be independent, so expectations add and exponential moments multiply.
A union bound over the copies gives a computable tail bound whenever each copy has one.
The computable positive witnesses of \thm{thm:cost} can likewise run on separate ports.
Finally, telescoping the tensor product of finite approximants gives the upper distance bound and transfers closure, since each remaining channel factor has diamond norm one.
The argument concerns existence of protocols and leaves their minimum depths undetermined.
\end{proof}

\section{Convergence promised in advance}\label{sec:difference}

Suppose Alice and Bob are promised convergence along a single protocol. Does this help them decide whether they can stop almost surely?
In \thm{thm:main} even convergence required an infinite branch. We now construct a family for which convergence is automatic and stopping still requires a branch.

Let $D_2(\an)$ denote the class of differences $P\setminus Q$ of two lightface analytic sets of integers.
A complete problem for this class asks, given two tree indices, whether the first tree has a branch and the second has none.

\begin{theorem}\label{thm:diff}
There is a computable family of real rational separable bipartite channels $\Lambda_e$ of fixed square dimensions with
\[
 \Lambda_e\in L\setminus F,\qquad
 \Lambda_e\in A\ \Longleftrightarrow\ T_e\text{ has a branch}.
\]
Thus $A$ remains $\an$-complete under the promise $L\setminus F$.
Without that extra promise, membership in $L\setminus A$ is $D_2(\an)$-complete, even on real rational separable bipartite inputs of fixed square dimensions in $C\setminus F$.
\end{theorem}

The initial vertex will offer two routes. One begins the computation. The other leads to a new sink with the product-vector obstruction of \sect{sec:gap}.
The second route always gives convergence, but an almost surely terminating protocol cannot enter the sink with positive probability.
There is a constraint on the design of this sink. Its output blocks must be fixed even when the protocol never takes this route, so the residual construction of \sect{sec:residual} must be able to supply them in full.

\subsection{A sink that requires a limit}

Each party has two real coordinates $(x,y)$. Within the sink let
\[
 q=3/4,\quad d=5/4,\quad \delta=1-q^2,\quad
 a(t)=(1,dt)^{\mathsf T},\quad b(t)=(1,t,t^2)^{\mathsf T},\quad
 B(t)=1+t^2+t^4 .
\]
For a unit vector $u$ with two coordinates the rule is $(x,y)=(1,|u_1|^2)$, indexing from zero.
For a unit vector $v$ with three coordinates it is $(x,y)=(|v_1|^2+|v_2|^2,|v_2|^2)$.
These rules extend affinely to densities. The normalized three-coordinate vector gives the positions
\[
 P(t)=\big((t^2+t^4)/B(t),t^4/B(t)\big),\qquad P_* = P(1/2)=(5/21,1/21).
\]
The sink has three labels. One is the pair of origins. The other two allow product densities supported on the respective subspaces
\[
 \operatorname{span}\{a(t)\otimes b(t)\},\qquad
 \operatorname{span}\{b(qt)\otimes a(t)\},
 \qquad t=\tfrac12 q^j,\quad j\ge0 .
\]
The coordinates are read from the local densities by the rules above.

At these last two labels $x_A+x_B\ge1$. At \emph{all} three labels $y_A,y_B$ are nonnegative and vanish together. Indeed, ordering the two-dimensional factor first, every product vector in the relevant span satisfies
\[
 c u_1v_0=d u_0v_1,\qquad c u_1v_1=d u_0v_2
\]
with $c=1$ or $q$. For nonzero factors these equations give $u_1=0$ exactly when $v_2=0$. Spectral decomposition proves the assertion for densities.

Starting both parties at $P_*$, a convergent process uses the identity
\[
 B(t)=\delta t^2\|a(t)\|^2+B(qt).
\]
The same identity holds with each term multiplied by its pair of coordinates, respectively $P(t)$, the pair for normalized $a(t)$, and $P(qt)$. This follows from $\delta d^2=1-q^4$. Alice splits by this rule and Bob does likewise on continuation. Their exits give the two designated vectors. The probability of reaching the cycle at $t$ is $B(t)^2/B(1/2)^2$ by telescoping. The live positions tend to the pair of origins with mass $1/B(1/2)^2=256/441$.

In a stopped process each finite value of $y$ is the conditional expectation of its terminal value.
If the terminal zeros coincide, so do the finite zeros. Since only one party changes at a time, neither coordinate can first reach zero at a finite time.
Yet the expected sum of the two $x$ coordinates would be $10/21$, forcing positive mass at the pair of origins.
We must make this argument work even when the protocol enters the sink at a random position.

\subsection{The extra choice}

A new start vertex $s'$ has initial tag $h'$ and just two outgoing edges, $f$ to the old start and $g$ to the new sink.
The edge $f$ replaces the old initial tag throughout the old graph, including its list at $B$.
We denote Alice's original starting point with this tag by $P_f$ and the pure mass on $h'$ by $P'$.
Alice has a new block on $g$ with a mass and two coordinates. Bob has two extra coordinates.
These pairs record displacements from $P_*$ and vanish on all old data.
We write $P_g$ for pure mass on $g$ with zero displacements.

The new root is $(P',e_{s'})$ with all auxiliary Bob coordinates zero. Its vertex list consists of
\[
 2P'-P_f,\qquad 2P'-P_g .
\]
The two edge tests have the usual Bob positions $2e_{s'}-e_j$ with zero auxiliary entries and the respective single Alice points $P_f,P_g$. At the new sink the vertex coordinate is its basis vector, Alice has mass one on $g$, and the three labels above specify the displacements from $P_*$. The old odd coordinates vanish there.

Alice selects either route by splitting equally between the corresponding list point and the edge point.
Bob then splits equally between the test and the successor.
The new sink gives convergence unconditionally. The old route gives almost sure termination if there is a branch.

Conversely, suppose a graph process stops almost surely at the allowed pairs.
The incidence equations \eq{eq:inc} still hold. The new Bob displacements are confined to $g$ just as the old odd coordinates were confined to $\ell$.
The orientation and balance arguments of Lemmas~\ref{lem:line} and \ref{lem:exit} therefore apply at $s'$.
The new sink has only an incoming edge, so after a crossing to it only its own terminals occur.
The initial tag forces total list weight $1/2$. Each crossing has the same weight as its test, and together the two crossings have weight $1/4$.

We can now avoid conditioning on entry to the new sink.
Let $T$ be the terminal time and $\sigma$ the time of crossing on $f$, or infinity otherwise, as in \eq{eq:sigma}.
Stopping at $T\wedge\sigma$ retains the entire continuation on $g$.
Outside the new sink all four terminal displacements vanish.
Adding the constant $P_*$ to each local displacement pair throughout the process, even off $g$, gives terminal $y$ coordinates that are nonnegative and vanish together.
Since the two $y$ coordinates start positive and can vanish only together, the origin label is impossible.

If the sink had positive mass, the conditional mean of $x_A+x_B$ there would be $10/21$ by subtraction of the off-sink contribution.
Every remaining sink label has sum at least one.
This forces all crossing mass onto $f$.

The $f$ crossing has Alice mean $P_f$ by its singleton test, with Bob fixed at the old start.
All subsequent terminals belong to the old graph.
Indeed $\beta_{s'}=0$ at the old start, and $\beta_{s'}$ is nonnegative on every terminal because $s'$ has no incoming edge.
It stays zero. The new sink coordinate is then nonnegative at the remaining terminals and starts at zero as well.
All extra coordinates vanish by conditioning on the old terminal set.
Averaging the continuations by \lem{lem:bary} now gives the old start. Thus a branch is necessary and bounded depth impossible by \prop{prop:extract}.

\subsection{Prescribing the new blocks}

We apply the encoding of \sect{sec:channel} to the enlarged payloads with their new centers.
For the two vector labels the isometries of \lem{lem:support} now implement the affine coordinate maps on \emph{both} sides.
The displacements are bounded by one, so the image of every density lies in the chosen simplex and the effects are positive and rational.
At most three input coordinates per isometry suffice.
Local output dimensions $4rD_A$ and $12D_B$ before flags accommodate the possible rank three of Bob's factor.
The local isometries preserve the product-vector test on their joint image.

For the two labels we prescribe the trace-one normalizations of the following matrices, transported through the corresponding isometries.
\begin{equation}\label{eq:escape}
 \sum_{j\ge0}\frac{\delta t^2}{B(1/2)^2}[a(t)\otimes b(t)],\qquad
 \sum_{j\ge0}\frac{\delta t^2}{B(1/2)^2}[b(qt)\otimes a(t)],
 \qquad t=\tfrac12 q^j .
\end{equation}
Here $[u]=uu^*$ as in \sect{sec:gap}.
Conditional on entry to the new sink, each unnormalized term includes the probability of reaching that cycle and taking the indicated exit.
Geometric summation gives rational separable matrices with ranges precisely the stated spans.
The origin and other new point labels use the usual point purifications.
On the surviving path the parties read the origin flag at truncation, with extensions tending to the origin purifications by continuity as in \prop{prop:arity}.
The mean readouts therefore converge to the prescribed sink law.

Since Bob's factor need no longer be pure, we make two changes to the completion in \sect{sec:residual}.
First, for a separable prescribed density $\Theta_j$ let $L^j$ be the \emph{mean} of the outer products of the payload barycentric vectors in a product decomposition. For payload indices $l,k$ the inverse of \eq{eq:encode} gives
\[
 G_{i,l}=2D_i|l\rangle\langle l|+(\Gamma_l(r_i)-2)I,\qquad
 L^j_{lk}=\Tr\big((G_{A,l}\otimes G_{B,k})\Tr_{\rm out}\Theta_j\big).
\]
Thus the array is rational and independent of the decomposition. Every entry is still at least $1/(4pq)$. Thus \eq{eq:arrays}--\eq{eq:flags} are rational with the same normalization and positivity proof. Here $p,q$ again refer to the simplex sizes.

Second, on either vector label the contribution $Z_j$ of our chosen graph process is zero or a scalar multiple of $\Theta_j$ with trace at most one, by \eq{eq:escape}.
Hence $Y_j=\tau_0\Theta_j-\rho Z_j$ is separable. The other residuals are products as before.
Compact convexification gives a finite product decomposition of each separable residual.
Each term becomes a separate proposal with its own trace and the original flag. Positivity puts every product in the support of that flag.
The sum in \eq{eq:residual} now ranges over these terms.
Preservation of the joint barycentric tensor up to and including the limit leaves its value unchanged, so the same proposal probabilities complete every block.
There is no need to compute the decomposition.

The two-hit argument of Lemmas~\ref{lem:limits} and \ref{lem:hits} applies without change to these supports. Only the new initial list uses $h'$, and no such point equals $P'$. In particular a terminating implementation gives a terminating graph process after a finite hit, and a bounded one preserves a finite depth bound. Padding as in \sect{sec:promise} gives the claimed family $\Lambda_e$.

\begin{proof}[Completion of the proof of \thm{thm:diff}]
Given two trees, we form $\Phi_i\otimes\Lambda_e$ with each laboratory holding its two ports.
Both $A$ and $L$ are preserved by products and reflected by either factor.
In one direction the parties run the protocols independently and interleave their steps, using full-sequence convergence from \prop{prop:arity} for $L$.
In the other they feed a product input to the unused ports and discard the corresponding outputs.

The product belongs to $C\setminus F$ by independent approximation and recovery of $\Phi_i$.
It belongs to $L\setminus A$ exactly when $T_i$ has a branch and $T_e$ has none.
The matching upper bound follows from \lem{lem:law}.
Fixing either tree index to make the other test decisive shows that the difference problem is neither analytic nor coanalytic.
\end{proof}

\section{Classical outputs and public measurements}\label{sec:classical}

A classical outcome can be local to a laboratory or public to both parties.
At termination the parties can always exchange their outcomes.
At a proposed readout of a continuing protocol, producing the message may consume a register needed for the next step.

\subsection{Local changes of output type}

\begin{corollary}\label{cor:measurement}
The classifications of $A,L$, hyperarithmetic schedules and $L\setminus A$ in Theorems~\ref{thm:main}, \ref{thm:rate} and \ref{thm:diff} hold with local classical outputs. Theorems~\ref{thm:main} and \ref{thm:rate} hold also for finite positive operator valued measures (POVMs) with a public answer, with the measurement channel as target. Input dimensions and outcome counts are fixed in each reduction.
\end{corollary}

\begin{proof}
The local change of output type comes from Schmid, Rosset and Buscemi \cite[Thm.~1, Fig.~4]{SRB}, who study local operations and shared randomness.
We verify the inverse on each output wire so that the argument covers signalling channels.

Coordinate isometries pad the output dimensions to powers of two. Each laboratory receives an extra quantum input of its padded output dimension.
It measures each output qubit and the matching new input qubit in the Bell basis and records the local results.
The resulting channel $\mathcal M(\Phi)$ has real rational entries for real rational $\Phi$ because the Bell projectors do.
Separable channels give separable measurements.

To recover $\Phi$, each party supplies the extra inputs as halves of locally prepared Bell pairs.
For one qubit let $O$ be the channel output, $B$ the new input and $C'$ the retained half.
With $\Omega=(|00\rangle+|11\rangle)/\sqrt2$ and $U\in\{I,X,Z,XZ\}$,
\[
 \big(\langle\Omega|_{OB}(I\otimes U^*)\otimes I_{C'}\big)
 \big(|\psi\rangle_O\otimes|\Omega\rangle_{BC'}\big)
   =\tfrac12\overline U|\psi\rangle_{C'} .
\]
Applying $U^{\mathsf T}$ on $C'$ gives the identity on vectors times $1/2$.
Each corrected outcome thus contributes one quarter of the identity channel, even in the presence of an arbitrary reference.
Tensoring these identities over the qubits and summing over outcomes recovers the padded channel. The local map in \eq{eq:pad} removes the padding.

Both transformations use local input and output processing with private memory.
The dimension bound of \sect{sec:model} preserves null events under the change of input probe.
On a continuing path the extra input or retained half stays intact.
Only termination or the chosen readout invokes the output processing.
The transformations thus work at all common depths without an extra split.
Both are contractive for diamond error, so the promises transfer, including the schedule comparison by \eq{eq:diamond}.

For a public POVM each laboratory receives a copy of the full pair of results.
The inverse remains local.
In the forward direction the parties can append two broadcasts at their stopping time, or at the last depth of a finite approximation.
This transfers both the positive witnesses and the promise in \thm{thm:main}.
For \thm{thm:rate}, a hyperarithmetic branch gives a terminating protocol with a hyperarithmetic tail bound by \lem{lem:bounded}.
The added broadcasts cost at most two steps. Conversely, the local inverse transfers any successful schedule.
This proves both the exceptional instance and the promised lower bound.

It remains to see why two copies of the answer suffice when the answer must be determined by the public history itself.
After dephasing both outputs, let $p,q$ be the conditional answer distributions on the probes given the public history at truncation.
The two answers are conditionally independent. Let $\epsilon$ be the conditional disagreement probability and $a$ the first maximizer of $p$. This choice is measurable in the history, and
\[
 1-\epsilon=\sum_i p_i q_i\le p_a,\qquad
 p_a q_a\ge 1-\epsilon-\sum_{i\ne a}p_i\ge 1-2\epsilon .
\]

Both parties can return $a$ while retaining the reference marginal.
The positive blocks that change labels have total trace at most $2\epsilon$, so the conditional trace cost is at most $4\epsilon$.
If the trace error from the copied target is $\delta$, testing for disagreement gives $\E\epsilon\le\delta/2$.
The resulting error is at most $3\delta$.
An index shift by two suffices for the schedule. At exact termination the replacement changes nothing almost surely, and on continuing paths it requires no broadcast.
\end{proof}

\subsection{A public answer on the infinite path}

The difference problem requires a convergent public protocol even when there is no terminating one. We must therefore handle the path that stays in the new sink forever.

\begin{proposition}\label{prop:public}
The two assertions of \thm{thm:diff} hold for finite POVMs with a public answer. In particular the difference problem is $D_2(\an)$-complete even for real rational separable POVMs with fixed input dimensions and a fixed number of outcomes in $C\setminus F$.
\end{proposition}

\begin{proof}
In the new sink the path that never exits has positive probability. A Bell measurement followed by a broadcast would consume a register needed for continuation.
We change the encoding so that the limiting flag needs no quantum output, while its reference still identifies the pair of origins in the converse.

\smallskip\noindent\emph{Making the origin a vertex.}
On either local payload space of \sect{sec:difference}, let $o$ be the new sink origin, $u$ the initial payload and $m$ the number of simplex vertices.
Let $x$ denote $5/21$ plus the first local displacement.
On the new sink data this is the sink coordinate $x$. Elsewhere it equals $x_*=5/21$.
On graph data and forward graph positions before residual completion,
\[
 0\le x\le1,\qquad \|a-o\|_\infty\le C x(a)
\]
with a computable uniform constant. Indeed at the sink only $x,y$ vary and $0\le y\le x$. Elsewhere the coordinates are uniformly bounded and $x=x_*$. These bounds include arbitrary local densities in the two vector encodings.

We use rational affine coordinates $x,z_1,\ldots,z_{m-2}$ vanishing at $o$, with $z_i(u)=0$.
These result from retaining $x$ and subtracting an appropriate multiple of $x$ from each remaining translated coordinate.
With $z_{m-1}=-\sum_{i<m-1}z_i$ and a sufficiently small fixed rational $\epsilon>0$ the barycentric coordinates are
\[
 1-x/2,\qquad x/(2(m-1))+\epsilon z_j,\quad 1\le j\le m-1 .
\]
The bound above permits all the last coordinates to be at least $x/(4(m-1))$. This map is invertible on the affine span. The origin is the first vertex. The first root weight is $37/42$, and each remaining weight is $5/(42(m-1))$, independently of the instance. The coefficients of the coordinate change are uniformly bounded since $x_*$ is fixed and $u$ is uniformly bounded.

\smallskip\noindent\emph{Weights and references.}
Let $a_l,b_k$ be the root payload weights on the two sides, with minima $m_A,m_B$, and set $w=m_A m_B$.
With $M_0$ graph labels, the formulas \eq{eq:arrays}--\eq{eq:flags} now have parameters
\[
 R_{lk}=a_l b_k,\qquad \tau_0=w/(16M_0),\qquad
 \rho=\tau_0 w/(16r),\qquad \lambda=4\rho .
\]
At the new start a list point has every payload weight at least half the corresponding minimum on both sides.
Thus $B_{lk}\ge\tau_0w/4-\rho>0$ and $2B_{lk}\le w/8$, giving $S_{lk}>0$.
In the normalization calculation of \prop{prop:channel}, the uniform weights $1/p,1/q$ become $a_l,b_k$.
For the residual proposals the success probabilities are $m_A,m_B$.
Alice's fallback barycentric vector is $(a-m_A\gamma)/(1-m_A)$ for proposed vector $\gamma$, and likewise for Bob.
Accepting joint successes with probability $2s_0/((1-\lambda)w)<1$ gives the same unconditional proposal masses as before.

We replace \eq{eq:encode} by a partition of each local reference basis into blocks indexed by the vertices of the full simplex, including its apex.
The block sizes are proportional to the \emph{full} root weights, with a common denominator for each party.
These fixed integers determine the local input dimensions.
Distributing each weight uniformly over its diagonal block encodes a full vector and makes the root maximally mixed.
The trace on each block recovers its weight even for arbitrary intermediate states.
Block projections thus play the role of the observables $G_{i,l}$ in \sect{sec:difference}.
The rational isometries of \lem{lem:support} still apply, allowing zero effects.

On the origin flag alone the local state is the normalized identity on the first payload block tensored with the fixed output $|0\rangle\langle0|$.
There is no purification of the reference. Every supported state gives the origin under the inverse map.
Here $Z_j$ is still zero or a scalar multiple of $\Theta_j$, so the residual proof applies.
The two-hit argument and the obstruction to stopping are unchanged.
On the surviving path the parties can simply return this flag and the fixed local states at truncation. The encoded references tend to the desired normalized block identities.

\smallskip\noindent\emph{Reading the answer.}
Before square padding, we retain the common flag of the modified channel.
On every flag except the origin the parties perform local Bell measurements on the remaining outputs and the extra inputs. The public answer includes both results.
On the origin flag they discard the extra inputs and return just the flag.
The local inverse uses the earlier corrections, preparing the fixed outputs on the origin flag.
In that block the original map already discards the input after selecting the outcome.
The inverse thus recovers the full channel, including its action on entangled inputs.

Every finite exit can accommodate the broadcasts.
At a common depth $n$ a protocol still live in the new sink returns the origin flag on truncation.
This rule depends only on the finite history. The parties need never decide whether the path will eventually exit.
While broadcasts are pending, they return a fixed public default.
For exit depth $S$ the pending mass is bounded by $\Pw(n-2<S\le n)$, which tends to zero even when $\Pw(S=\infty)>0$.
On the surviving part the local references converge to the origin references and the untouched extra inputs are discarded at readout.
This gives one convergent public protocol on every instance, and a terminating one when the tree has a branch.
The local inverse excludes finite implementation and proves the converse for termination.

Finally we pair this measurement with the public measurement for $\Phi_i$ from Corollary~\ref{cor:measurement}.
If $T_i$ has a branch the parties can interleave its terminating protocol with the convergent one and read the pair of answers.
Otherwise recovery of $\Phi_i$ excludes convergence. Termination requires branches in both trees.
The product therefore gives the difference reduction of \thm{thm:diff}.
\end{proof}

\subsection{An example with nine public answers}\label{sec:nine}

The sink alone gives a real rational separable POVM in $L\setminus A$ on two qutrits.
We specify each effect by the unnormalized reference state on the probes. The effect is nine times the transpose of that state.

We retain $a(t),b(t),B(t),d,\delta$ and the ratio $q=3/4$ of the new sink, now starting at $t=1$.
The local live reference state is
\[
 B(t)^{-1}\operatorname{diag}(1,t^2,t^4).
\]
It starts at $I/3$. With $a(t)$ embedded in the last two coordinates, the identity for $B(t)$ holds entrywise for the unnormalized diagonals.
The same alternating splits therefore work with diagonal states.
The path that never exits has probability $1/9$ and contributes to the first public answer, with both limiting references equal to $|0\rangle\langle0|$.
At truncation the parties give this answer if they are still live or awaiting the sign broadcasts.

On either exit the parties split their diagonals into pure vectors by independent uniform signs.
With the two-coordinate factor first, the unnormalized vectors are
\[
 (1,\alpha dt),\qquad (1,\beta ct,\gamma c^2t^2),
 \qquad \alpha,\beta,\gamma\in\{-1,1\},
\]
with $c=1$ at Alice's exit and $c=q$ at Bob's.
The parties broadcast the signs and record only the exit type and the two signs $\alpha\beta,\alpha\beta\gamma$.
These give eight more answers.
Each corresponding block is the sum of outer products of the unnormalized tensor vectors over $t=q^j$, $j\ge0$, and the sign triples giving that answer, with weight $\delta t^2/(8B(1)^2)$ per term.
Geometric summation gives rational matrices. By the split identities their sum with the first block is $I/9$.
The bounded delay for sign broadcasts leaves convergence unchanged.

For a recorded sign pair $(r,s)$, we again put the two-dimensional factor first and index it from zero within its plane.
Every product vector in the range of the corresponding block satisfies
\[
 c u_1v_0=r d u_0v_1,\qquad c u_1v_1=s d u_0v_2 .
\]
Indeed each generating vector satisfies these linear relations on tensor entries. If $u_1=0$ then $u_0\ne0$ forces $v_1=v_2=0$. If $v_2=0$ but $u_1\ne0$, the second relation gives $v_1=0$ and the first gives $v_0=0$, a contradiction. Thus the last-coordinate probabilities vanish together on every supported product vector, and hence on product densities by pairing their local eigenvectors. The same is true of the first answer. At termination these probabilities cannot reach zero from $1/3$ by the one-party martingale argument. The first answer, however, must occur with probability $1/9$ and gives both zeros. Thus no almost surely terminating implementation exists.

\subsection{Why this obstruction uses rank four}

Each of the eight exit effects has rank four.
For a fixed sign triple the unnormalized vector has four nonzero polynomial coefficients of degrees zero through three on disjoint coordinate sets.
Interpolation gives the lower bound of four, and the two independent signed equations in a six-dimensional space give the upper bound.
Is this rank necessary? For the particular obstruction by simultaneous zeros, the answer is yes.

\begin{proposition}\label{prop:rank}
Suppose a finite bipartite POVM with effects $M_j$ belongs to $L$, and each effect has rank at most three. Let $P,Q$ be nonzero positive semidefinite local observables on the references. Suppose that on every unit product vector $u\otimes v$ in any $\ran M_j^{\mathsf T}$,
\[
 \langle u,Pu\rangle=0\quad\Longleftrightarrow\quad\langle v,Qv\rangle=0 .
\]
Then no nonzero effect has transposed range contained in $\ker P\otimes\ker Q$.
\end{proposition}
\begin{proof}
Let $x,y$ denote the two expectations on unit factors.
The rank bound turns the qualitative condition of simultaneous vanishing into a quantitative one.
We claim that there are constants $0<c\le C<\infty$ such that $cx\le y\le Cx$ on all the specified products.

In one transposed range let $a_i\otimes b_i$ be a basis of the span of its product vectors. A range without such vectors imposes no condition.
There are at most three basis elements.
Whenever one local line is fixed, its expectation is constant. If it vanishes, both expectations vanish.
Otherwise the other expectation has a positive minimum on the compact set of allowed unit factors.

If the $a_i$ are independent, applying their dual functionals to $u\otimes v=\sum_i t_i a_i\otimes b_i$ shows that each $b_i$ with $t_i\ne0$ is parallel to $v$.
This leaves just finitely many fixed lines. The argument is symmetric in the parties.

It remains to treat three basis vectors with both local spans of dimension two.
In orthonormal coordinates the product vectors span a hyperplane in $\mathbb C^2\otimes\mathbb C^2$.
Its equation on products is $u^{\mathsf T}Hv=0$ for a nonzero two-by-two matrix $H$.
At rank one this equation factors, fixing one local line or the other. At rank two we define
\[
 D=\begin{pmatrix}0&-1\\1&0\end{pmatrix}H^{\mathsf T}.
\]
By bilinearity, for each unit $u$ the solutions form the line through $Du$.
On this line $y=\langle u,D^*QD u\rangle/\|Du\|^2$, with the observables compressed to the local spans.
The positive forms $P$ and $D^*QD$ have the same kernel.
On its orthogonal complement each bounds the other up to a positive constant, and $\|Du\|$ is bounded above and away from zero.
This proves comparability, including when both forms vanish identically.
A common pair of constants works for the finitely many effects. Averaging over all pairs of local eigenvectors gives the same bounds for supported product densities.

Let $X_n,Y_n$ denote the observable values on the two references.
Along the common readout depths the laws of the references and dephased readouts have a weak subsequential limit as in \prop{prop:arity}.
Its reference marginal is the law of the original limiting references.
In this joint limit the labels agree almost surely, and independence within each product forces a single label.
With $D_{\rm in}$ the joint input dimension, the mean reference block for label $j$ is $M_j^{\mathsf T}/D_{\rm in}$.
Testing against the projection onto its kernel gives zero mean leakage.
Hence almost every product assigned to this label is supported on the required range.

It follows on the original probability space that $c X_\infty\le Y_\infty\le C X_\infty$. A nonzero effect in the stated kernel would give $\Pw(X_\infty=0)\ge\Tr M_j/D_{\rm in}>0$. We rule this out by conditioning. Since $X_n,Y_n$ and $X_nY_n$ are bounded martingales,
\[
 c\,\E[X_\infty^2\mid\F_n]\le X_nY_n\le C X_n^2 .
\]
Indeed the middle term is $\E[X_\infty Y_\infty\mid\F_n]$ and $Y_n\le CX_n$ by conditioning. The two means vanish together, start positive and cannot change together, so $X_n>0$ almost surely at every finite time. Conditional Cauchy--Schwarz gives
\[
 \Pw(X_\infty>0\mid\F_n)
 \ge \frac{X_n^2}{\E[X_\infty^2\mid\F_n]}\ge c/C .
\]
The event belongs to the sigma field generated by the finite histories. Hence the left side converges almost surely to its indicator, forcing $X_\infty>0$ almost surely.
\end{proof}

The example of \sect{sec:nine} realizes the obstruction with $P=Q=|2\rangle\langle2|$. One can see where comparability fails. On the normalized generators of an Alice exit, the last-coordinate probabilities are
\[
 x=\frac{d^2t^2}{1+d^2t^2},\qquad y=\frac{t^4}{1+t^2+t^4}.
\]
They approach zero together while $y/x\to0$. Thus rank four is sharp for this obstruction. The argument gives no general equivalence of $A$ and $L$ for effects of rank at most three.

\section{Conclusions and finite checks}\label{sec:checks}

Some channels admit arbitrarily accurate readouts on one growing protocol, yet no protocol can implement them exactly and announce completion almost surely.
Even under the promise of convergence on one tree, deciding $A$ retains its full complexity.
After padding to a common signature, every inclusion $F\subsetneq A\subsetneq L\subsetneq C\subsetneq S$ is strict.
For the separation of the two infinite models, \thm{thm:gap} needs only qubit inputs and outputs over $\Q(i)$, or three output levels per party over $\Q$.
These examples leave open the minimum dimensions needed for the decision lower bounds.

The question about Alice's first measurement also has a quantitative answer.
When she knows the required accuracy in advance, a computable depth bound suffices for independent finite approximation throughout the closure.
If she must be able to continue the same protocol, \thm{thm:rate} gives a single channel for which every hyperarithmetic depth bound fails, even though an exact protocol can stop almost surely.

The accompanying \texttt{verify.py} checks finite rational identities used in the constructions.
For both instances of \eq{eq:small} it sums the two exit series entrywise, checks the coefficient ranks, full Choi rank and joint reference, and tests the split and vector formulas at sample parameters.
The obstruction to almost sure termination rests on the analytic range argument.
For \eq{eq:escape} the script checks the two auxiliary matrices, their ranges and the joint coordinate moments before the local isometries.
It also checks all four Bell corrections on qubit matrix units, the public choice bound on a finite grid and the nine qutrit reference blocks, including their ranks, signed range equations and normalization.

For the side test the checks cover the terminal geometry, growth inequalities on a finite grid, sample trees and a balanced law excluded by the martingale argument.
In a one-counter example with a choice, countdown and return, the script sums periodic laws exactly, checks unfinished prefixes and reconstructs the residual completion, including the effects defining the rational isometries.
Further checks cover the variance identity, examples of \eq{eq:thin} with small end weights, rounding of the stage exponents, smoothing constants, the threshold calculation and crossing links of small cycles.

\begin{samepage}The one-counter example illustrates the channel construction. The script does not implement a universal interpreter, decide real feasibility or extract a branch.
The arguments for infinite trees, compactness, hyperarithmetic witnesses, the recurrence in \prop{prop:moments}, the public measurement reductions and uniform error bounds are analytic.\end{samepage}

\section*{Author contributions and use of AI}
Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.

\end{document}